\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm,top=26mm,bottom=28mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage[colorlinks,linkcolor={blue!45!black},citecolor={blue!45!black},urlcolor={blue!45!black},pdfdisplaydoctitle]{hyperref}
\usepackage{xurl}
\hypersetup{pdftitle={Companion to The algebraic geometry of Alexander Grothendieck and its development. Book V: The Crossing of Tame Country},
  pdfauthor={Claude Opus 5.5 (Anthropic), effort max}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\newtheorem{counterexample}[theorem]{Counterexample}
\theoremstyle{remark}

\newcommand{\Q}{\mathrm{Q}}
\newcommand{\Log}{\mathcal L}

\newcommand{\Z}{\mathbb Z}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Shv}{\operatorname{Shv}}
\newcommand{\Map}{\operatorname{Map}}
\newcommand{\Fun}{\operatorname{Fun}}
\newcommand{\Cat}{\mathrm{Cat}}
\newcommand{\EX}{\mathbf{EX}}

\newcommand{\sqleq}{\sqsubseteq}
\newcommand{\hex}[1]{\href{https://hexagonmath.org/#1}{hexagon:#1}}

\newcommand{\Vid}{2612.03195v2}
\newcommand{\V}{\hyperlink{bookV}{V}}

\makeatletter
\newcommand{\vn}[1]{\@ifundefined{vn@#1}{\PackageError{vrefs}{Book V label #1 is not defined}{}}{\csname vn@#1\endcsname}}
\newcommand{\vp}[1]{\@ifundefined{vp@#1}{\PackageError{vrefs}{Book V label #1 is not defined}{}}{\csname vp@#1\endcsname}}
\makeatother
\makeatletter
\@namedef{vn@agdesc:finite}{1.3}\@namedef{vp@agdesc:finite}{3}
\@namedef{vn@agdesc:hypercomplete}{1.4}\@namedef{vp@agdesc:hypercomplete}{5}
\@namedef{vn@agdesc:intersections}{1.5}\@namedef{vp@agdesc:intersections}{5}
\@namedef{vn@agdesc:sharp-object}{1.6}\@namedef{vp@agdesc:sharp-object}{6}
\@namedef{vn@agdesc:stalk}{1.2}\@namedef{vp@agdesc:stalk}{3}
\@namedef{vn@bv:assembly:circle-bundle-theorem}{2.14}\@namedef{vp@bv:assembly:circle-bundle-theorem}{95}
\@namedef{vn@bv:assembly:theorem}{2.11}\@namedef{vp@bv:assembly:theorem}{90}
\@namedef{vn@bv:c405:main}{2.25}\@namedef{vp@bv:c405:main}{111}
\@namedef{vn@bv:c4:band-theorem}{2.18}\@namedef{vp@bv:c4:band-theorem}{103}
\@namedef{vn@bv:c4:flag-theorem}{2.16}\@namedef{vp@bv:c4:flag-theorem}{101}
\@namedef{vn@bv:c4:spectral-sequence}{2.21}\@namedef{vp@bv:c4:spectral-sequence}{106}
\@namedef{vn@bv:c4:whole-strata}{2.85}\@namedef{vp@bv:c4:whole-strata}{265}
\@namedef{vn@bv:c4:whole-strata:VII}{2.13.5}\@namedef{vp@bv:c4:whole-strata:VII}{279}
\@namedef{vn@bv:cm:categorical-components}{2.78}\@namedef{vp@bv:cm:categorical-components}{253}
\@namedef{vn@bv:cm:nonmanifold-faces}{2.76}\@namedef{vp@bv:cm:nonmanifold-faces}{241}
\@namedef{vn@bv:cm:source-collars}{2.73}\@namedef{vp@bv:cm:source-collars}{237}
\@namedef{vn@bv:cm:suspension-factor}{2.74}\@namedef{vp@bv:cm:suspension-factor}{239}
\@namedef{vn@bv:i:exit-comparison}{2.61}\@namedef{vp@bv:i:exit-comparison}{161}
\@namedef{vn@bv:i:genus-four}{2.62}\@namedef{vp@bv:i:genus-four}{162}
\@namedef{vn@bv:nc:comparison}{2.63}\@namedef{vp@bv:nc:comparison}{166}
\@namedef{vn@bv:rl:main}{2.65}\@namedef{vp@bv:rl:main}{178}
\@namedef{vn@bv:sf:singular-maps}{2.66}\@namedef{vp@bv:sf:singular-maps}{192}
\@namedef{vn@c3elliptic-v1:prop:cm-h}{4.62}\@namedef{vp@c3elliptic-v1:prop:cm-h}{805}
\@namedef{vn@c3elliptic-v1:prop:h-formula}{4.60}\@namedef{vp@c3elliptic-v1:prop:h-formula}{791}
\@namedef{vn@c3elliptic-v1:prop:h-zero}{4.61}\@namedef{vp@c3elliptic-v1:prop:h-zero}{792}
\@namedef{vn@c3lefschetz-v1:prop:lefschetz-integral}{4.59}\@namedef{vp@c3lefschetz-v1:prop:lefschetz-integral}{777}
\@namedef{vn@c4-fgm-carry-repair}{5.4.8}\@namedef{vp@c4-fgm-carry-repair}{862}
\@namedef{vn@cex:c4-masser-undivided}{4.64}\@namedef{vp@cex:c4-masser-undivided}{833}
\@namedef{vn@cor-concordance-cycle-presentation}{3.26}\@namedef{vp@cor-concordance-cycle-presentation}{330}
\@namedef{vn@cor-forms-harding}{6.3}\@namedef{vp@cor-forms-harding}{878}
\@namedef{vn@cor-forms-kcomplete}{6.4}\@namedef{vp@cor-forms-kcomplete}{879}
\@namedef{vn@cor-truncated-exits}{1.62}\@namedef{vp@cor-truncated-exits}{64}
\@namedef{vn@cor:casson-four-torus}{3.76}\@namedef{vp@cor:casson-four-torus}{481}
\@namedef{vn@cor:casson-four-trace-fibre}{3.72}\@namedef{vp@cor:casson-four-trace-fibre}{468}
\@namedef{vn@cor:casson-infinite-rank}{3.67}\@namedef{vp@cor:casson-infinite-rank}{443}
\@namedef{vn@cor:casson-supported-four}{3.74}\@namedef{vp@cor:casson-supported-four}{470}
\@namedef{vn@cor:casson-supported-three}{3.65}\@namedef{vp@cor:casson-supported-three}{440}
\@namedef{vn@cor:frontier-embedded-smooth}{3.92}\@namedef{vp@cor:frontier-embedded-smooth}{528}
\@namedef{vn@cor:frontier-intrinsic-pl}{3.94}\@namedef{vp@cor:frontier-intrinsic-pl}{536}
\@namedef{vn@cor:strong-real}{4.2}\@namedef{vp@cor:strong-real}{562}
\@namedef{vn@corr:a-withdrawn-singleton-calculation-in-the-branching-interval-example}{56.5}\@namedef{vp@corr:a-withdrawn-singleton-calculation-in-the-branching-interval-example}{1387}
\@namedef{vn@corr:automatic-c4-and-the-proposed-connecting-families}{27.3}\@namedef{vp@corr:automatic-c4-and-the-proposed-connecting-families}{1221}
\@namedef{vn@corr:comparable-pairs-do-not-replace-the-two-strata-clause}{32.2}\@namedef{vp@corr:comparable-pairs-do-not-replace-the-two-strata-clause}{1250}
\@namedef{vn@corr:descending-chains-do-not-imply-finite-principal-height}{19.7}\@namedef{vp@corr:descending-chains-do-not-imply-finite-principal-height}{1153}
\@namedef{vn@corr:equality-irreducibility-and-the-typed-atlas-scholie}{14.12}\@namedef{vp@corr:equality-irreducibility-and-the-typed-atlas-scholie}{1110}
\@namedef{vn@corr:grothendieck-an-omitted-mixed-finite-set-relation}{1.34}\@namedef{vp@corr:grothendieck-an-omitted-mixed-finite-set-relation}{35}
\@namedef{vn@corr:grothendieck-closure-under-bounded-unions}{11.13}\@namedef{vp@corr:grothendieck-closure-under-bounded-unions}{1076}
\@namedef{vn@corr:grothendieck-five-numerical-period-predictions}{4.58}\@namedef{vp@corr:grothendieck-five-numerical-period-predictions}{776}
\@namedef{vn@corr:grothendieck-restriction-and-joins-in-cote-156-4}{15.3}\@namedef{vp@corr:grothendieck-restriction-and-joins-in-cote-156-4}{1121}
\@namedef{vn@corr:grothendieck-the-all-target-test-at-at-14-bis}{10.15}\@namedef{vp@corr:grothendieck-the-all-target-test-at-at-14-bis}{1054}
\@namedef{vn@corr:grothendieck-the-assertion-that-suprema-become-unions}{11.12}\@namedef{vp@corr:grothendieck-the-assertion-that-suprema-become-unions}{1076}
\@namedef{vn@corr:grothendieck-the-compatibility-only-cosupport-formula}{11.14}\@namedef{vp@corr:grothendieck-the-compatibility-only-cosupport-formula}{1077}
\@namedef{vn@corr:grothendieck-the-earlier-three-coordinate-equation}{1.35}\@namedef{vp@corr:grothendieck-the-earlier-three-coordinate-equation}{35}
\@namedef{vn@corr:grothendieck-the-normal-sequence-prime-indices}{2.64}\@namedef{vp@corr:grothendieck-the-normal-sequence-prime-indices}{177}
\@namedef{vn@corr:grothendieck-the-proposed-boolean-support-lattice}{11.15}\@namedef{vp@corr:grothendieck-the-proposed-boolean-support-lattice}{1077}
\@namedef{vn@corr:grothendieck-two-predecessors-do-not-force-a-simplex}{17.6}\@namedef{vp@corr:grothendieck-two-predecessors-do-not-force-a-simplex}{1137}
\@namedef{vn@corr:the-automatic-heredity-assertion-in-the-proposition-scholie}{31.2}\@namedef{vp@corr:the-automatic-heredity-assertion-in-the-proposition-scholie}{1243}
\@namedef{vn@corr:the-final-sigma-implication-diagram}{45.2}\@namedef{vp@corr:the-final-sigma-implication-diagram}{1324}
\@namedef{vn@corr:the-main-cross-open-law-does-not-imply-the-parenthetical}{39.3}\@namedef{vp@corr:the-main-cross-open-law-does-not-imply-the-parenthetical}{1286}
\@namedef{vn@corr:the-preliminary-cont-2-partition-consequence}{34.2}\@namedef{vp@corr:the-preliminary-cont-2-partition-consequence}{1259}
\@namedef{vn@corr:the-presumption-of-automatic-object-uniqueness}{26.2}\@namedef{vp@corr:the-presumption-of-automatic-object-uniqueness}{1213}
\@namedef{vn@corr:the-shortened-at-star-membership-clause}{42.3}\@namedef{vp@corr:the-shortened-at-star-membership-clause}{1307}
\@namedef{vn@corr:the-terminal-two-way-incidence-assertion}{20.5}\@namedef{vp@corr:the-terminal-two-way-incidence-assertion}{1163}
\@namedef{vn@corr:the-zero-complement-coordinate-in-the-generated-boolean-algebra}{62.2}\@namedef{vp@corr:the-zero-complement-coordinate-in-the-generated-boolean-algebra}{1419}
\@namedef{vn@ex-forms-openparts}{6.8}\@namedef{vp@ex-forms-openparts}{929}
\@namedef{vn@ex-sphere-exits}{1.63}\@namedef{vp@ex-sphere-exits}{65}
\@namedef{vn@ex-tube-parallel-rotations}{1.41}\@namedef{vp@ex-tube-parallel-rotations}{42}
\@namedef{vn@ex:abelian-lift-f5-obstruction}{4.22}\@namedef{vp@ex:abelian-lift-f5-obstruction}{617}
\@namedef{vn@ex:bv:quinn-components}{2.81}\@namedef{vp@ex:bv:quinn-components}{261}
\@namedef{vn@ex:forms-hjl-orthogonal-join}{6.10}\@namedef{vp@ex:forms-hjl-orthogonal-join}{956}
\@namedef{vn@ex:forms-hjl-orthogonal-join:proof}{6.22.1}\@namedef{vp@ex:forms-hjl-orthogonal-join:proof}{956}
\@namedef{vn@ex:pc-controlled-rotation}{2.35}\@namedef{vp@ex:pc-controlled-rotation}{134}
\@namedef{vn@ex:successor-sheaf-obstruction}{1.44}\@namedef{vp@ex:successor-sheaf-obstruction}{46}
\@namedef{vn@graphv:classification}{1.72}\@namedef{vp@graphv:classification}{73}
\@namedef{vn@graphv:closures}{1.73}\@namedef{vp@graphv:closures}{78}
\@namedef{vn@ht:cor-forms-span}{7.2}\@namedef{vp@ht:cor-forms-span}{980}
\@namedef{vn@ht:prop-forms-corresp}{7.1}\@namedef{vp@ht:prop-forms-corresp}{979}
\@namedef{vn@lem-concordance-finite-join-resolution}{3.52}\@namedef{vp@lem-concordance-finite-join-resolution}{406}
\@namedef{vn@lem-concordance-finite-spatial-regularization}{3.50}\@namedef{vp@lem-concordance-finite-spatial-regularization}{400}
\@namedef{vn@magatelier:comparison}{14.8}\@namedef{vp@magatelier:comparison}{1103}
\@namedef{vn@magatelier:diamond}{14.9}\@namedef{vp@magatelier:diamond}{1105}
\@namedef{vn@magatelier:reading-controls}{14.10}\@namedef{vp@magatelier:reading-controls}{1108}
\@namedef{vn@mc:fourpoint}{13.2}\@namedef{vp@mc:fourpoint}{1094}
\@namedef{vn@mc:main}{13.1}\@namedef{vp@mc:main}{1089}
\@namedef{vn@prop-closed-reconstruction}{1.39}\@namedef{vp@prop-closed-reconstruction}{40}
\@namedef{vn@prop-concordance-five-stable}{3.24}\@namedef{vp@prop-concordance-five-stable}{323}
\@namedef{vn@prop-concordance-relative-hausdorff-regularization}{3.53}\@namedef{vp@prop-concordance-relative-hausdorff-regularization}{408}
\@namedef{vn@prop-exit-flags}{1.60}\@namedef{vp@prop-exit-flags}{62}
\@namedef{vn@prop-metric-explicit-integer-bounds}{3.57}\@namedef{vp@prop-metric-explicit-integer-bounds}{427}
\@namedef{vn@prop-normal-map}{1.43}\@namedef{vp@prop-normal-map}{45}
\@namedef{vn@prop-recursive-exits}{1.58}\@namedef{vp@prop-recursive-exits}{59}
\@namedef{vn@prop-synchronized-tubes}{1.36}\@namedef{vp@prop-synchronized-tubes}{36}
\@namedef{vn@prop-tame-germ}{1.55}\@namedef{vp@prop-tame-germ}{55}
\@namedef{vn@prop-tube-basechange}{1.38}\@namedef{vp@prop-tube-basechange}{39}
\@namedef{vn@prop-uniform-tube}{1.46}\@namedef{vp@prop-uniform-tube}{47}
\@namedef{vn@prop:all-finite-comparisons}{1.10}\@namedef{vp@prop:all-finite-comparisons}{12}
\@namedef{vn@prop:b5-forest}{1.16}\@namedef{vp@prop:b5-forest}{17}
\@namedef{vn@prop:b6-all-degree-countermodel}{1.26}\@namedef{vp@prop:b6-all-degree-countermodel}{26}
\@namedef{vn@prop:b6-earlier-151-003}{1.32}\@namedef{vp@prop:b6-earlier-151-003}{34}
\@namedef{vn@prop:b6-final-sigma-three}{1.31}\@namedef{vp@prop:b6-final-sigma-three}{33}
\@namedef{vn@prop:bvgh-corner-criterion}{2.45}\@namedef{vp@prop:bvgh-corner-criterion}{141}
\@namedef{vn@prop:bvgh-cylinder-realization}{2.37}\@namedef{vp@prop:bvgh-cylinder-realization}{136}
\@namedef{vn@prop:c4-masser-corrected}{4.63}\@namedef{vp@prop:c4-masser-corrected}{828}
\@namedef{vn@prop:cm-horizontal-jets}{5.1}\@namedef{vp@prop:cm-horizontal-jets}{839}
\@namedef{vn@prop:cm-horizontal-jets:proof}{5.3}\@namedef{vp@prop:cm-horizontal-jets:proof}{840}
\@namedef{vn@prop:elliptic-gfunction}{4.18}\@namedef{vp@prop:elliptic-gfunction}{600}
\@namedef{vn@prop:frontier-boolean-human}{3.101}\@namedef{vp@prop:frontier-boolean-human}{550}
\@namedef{vn@prop:frontier-largest-regular-counterexample}{3.103}\@namedef{vp@prop:frontier-largest-regular-counterexample}{552}
\@namedef{vn@prop:graph-rank}{4.14}\@namedef{vp@prop:graph-rank}{587}
\@namedef{vn@prop:independent-earring-comparison}{1.50}\@namedef{vp@prop:independent-earring-comparison}{51}
\@namedef{vn@prop:independent-finite-fibre-comparison}{1.48}\@namedef{vp@prop:independent-finite-fibre-comparison}{49}
\@namedef{vn@prop:local-filling-subdivision}{1.13}\@namedef{vp@prop:local-filling-subdivision}{14}
\@namedef{vn@prop:mock-splitting-scalar}{4.19}\@namedef{vp@prop:mock-splitting-scalar}{602}
\@namedef{vn@prop:ordinary-denominator}{4.20}\@namedef{vp@prop:ordinary-denominator}{607}
\@namedef{vn@prop:ordinary-theta-criterion}{4.28}\@namedef{vp@prop:ordinary-theta-criterion}{634}
\@namedef{vn@prop:period-one-place-frobenius}{4.23}\@namedef{vp@prop:period-one-place-frobenius}{618}
\@namedef{vn@prop:period-product-jets}{4.29}\@namedef{vp@prop:period-product-jets}{639}
\@namedef{vn@prop:shape-test}{1.12}\@namedef{vp@prop:shape-test}{13}
\@namedef{vn@prop:theta-growth}{4.16}\@namedef{vp@prop:theta-growth}{592}
\@namedef{vn@prop:theta-torsion}{4.17}\@namedef{vp@prop:theta-torsion}{595}
\@namedef{vn@q14boundary:components}{12.1}\@namedef{vp@q14boundary:components}{1079}
\@namedef{vn@q14cells:prop:lift-recognition}{8.3}\@namedef{vp@q14cells:prop:lift-recognition}{1014}
\@namedef{vn@q14cells:prop:orbit-disjunction}{8.4}\@namedef{vp@q14cells:prop:orbit-disjunction}{1016}
\@namedef{vn@q14cells:prop:signed-recognition}{8.1}\@namedef{vp@q14cells:prop:signed-recognition}{1001}
\@namedef{vn@q14events:main}{11.1}\@namedef{vp@q14events:main}{1056}
\@namedef{vn@rem:b6-source-readings}{1.33}\@namedef{vp@rem:b6-source-readings}{35}
\@namedef{vn@tetikv:empty}{1.70}\@namedef{vp@tetikv:empty}{70}
\@namedef{vn@tetikv:indexing}{1.24.1}\@namedef{vp@tetikv:indexing}{71}
\@namedef{vn@tetikv:nonempty}{1.71}\@namedef{vp@tetikv:nonempty}{71}
\@namedef{vn@thm-concordance-component-comparison}{3.22}\@namedef{vp@thm-concordance-component-comparison}{318}
\@namedef{vn@thm-concordance-effective-two-cycles}{3.48}\@namedef{vp@thm-concordance-effective-two-cycles}{388}
\@namedef{vn@thm-concordance-eleven-arrows}{3.28}\@namedef{vp@thm-concordance-eleven-arrows}{349}
\@namedef{vn@thm-concordance-low-dimensional-comparison}{3.41}\@namedef{vp@thm-concordance-low-dimensional-comparison}{367}
\@namedef{vn@thm-concordance-pl-all-homotopy-coefficients}{3.8}\@namedef{vp@thm-concordance-pl-all-homotopy-coefficients}{299}
\@namedef{vn@thm-concordance-pl-definable-all-fields}{3.49}\@namedef{vp@thm-concordance-pl-definable-all-fields}{399}
\@namedef{vn@thm-concordance-stabilization}{3.23}\@namedef{vp@thm-concordance-stabilization}{321}
\@namedef{vn@thm-concordance-torus-components}{3.25}\@namedef{vp@thm-concordance-torus-components}{328}
\@namedef{vn@thm-forms-class}{6.1}\@namedef{vp@thm-forms-class}{878}
\@namedef{vn@thm-forms-completion}{6.2}\@namedef{vp@thm-forms-completion}{878}
\@namedef{vn@thm-forms-puncture}{6.5}\@namedef{vp@thm-forms-puncture}{879}
\@namedef{vn@thm-forms-puncture:proof}{6.7}\@namedef{vp@thm-forms-puncture:proof}{896}
\@namedef{vn@thm:abelian-lift-exact-image}{4.21}\@namedef{vp@thm:abelian-lift-exact-image}{612}
\@namedef{vn@thm:b6-elementary-presentation}{1.28}\@namedef{vp@thm:b6-elementary-presentation}{28}
\@namedef{vn@thm:b6-low-degree-presentation}{1.30}\@namedef{vp@thm:b6-low-degree-presentation}{31}
\@namedef{vn@thm:b6-old-generator-isomorphism}{1.29}\@namedef{vp@thm:b6-old-generator-isomorphism}{30}
\@namedef{vn@thm:bvgh-collage}{2.49}\@namedef{vp@thm:bvgh-collage}{143}
\@namedef{vn@thm:casson-aspherical-verified}{3.75}\@namedef{vp@thm:casson-aspherical-verified}{471}
\@namedef{vn@thm:casson-four-endpoint-obstruction}{3.71}\@namedef{vp@thm:casson-four-endpoint-obstruction}{460}
\@namedef{vn@thm:casson-moving-end}{3.64}\@namedef{vp@thm:casson-moving-end}{438}
\@namedef{vn@thm:casson-sphere-stabilization}{3.69}\@namedef{vp@thm:casson-sphere-stabilization}{454}
\@namedef{vn@thm:five-marking-relations}{3.81}\@namedef{vp@thm:five-marking-relations}{504}
\@namedef{vn@thm:five-residual-exact-sequence}{3.83}\@namedef{vp@thm:five-residual-exact-sequence}{506}
\@namedef{vn@thm:frontier-local-tests}{3.91}\@namedef{vp@thm:frontier-local-tests}{527}
\@namedef{vn@thm:membership-not-descent}{1.7}\@namedef{vp@thm:membership-not-descent}{7}
\@namedef{vn@thm:oc-closed-embedding-criterion}{2.6}\@namedef{vp@thm:oc-closed-embedding-criterion}{85}
\@namedef{vn@thm:oc-component-order}{2.3}\@namedef{vp@thm:oc-component-order}{83}
\@namedef{vn@thm:pc-order-equivalence}{2.31}\@namedef{vp@thm:pc-order-equivalence}{121}
\@namedef{vn@thm:period-projector-density-classification}{4.26}\@namedef{vp@thm:period-projector-density-classification}{626}
\@namedef{vn@thm:strong-main}{4.1}\@namedef{vp@thm:strong-main}{562}
\@namedef{vn@thm:unbounded-puncture-family}{6.7}\@namedef{vp@thm:unbounded-puncture-family}{891}
\makeatother

\begin{document}
\thispagestyle{plain}
\begin{center}
{\large Companion to\par}
\vspace{4pt}
{\LARGE\bfseries The algebraic geometry of Alexander Grothendieck\\ and its development. Book~V: The Crossing of Tame Country\par}
\vspace{6pt}
{\large Tame topology, stratified spaces and topoi, and the geometry of forms\par}
\vspace{12pt}
{\normalsize AI-created by Claude Opus~5.5 (Anthropic), effort max, from Book~V,\\
AI-created by GPT-6 Astra (OpenAI), ChatGPT Pro mode. No human has checked the mathematics.\par}
\vspace{4pt}
{\small 17 December 2026\par}
\end{center}

\begin{abstract}
\noindent Book~V of the series on Grothendieck's mathematics (\hex{\Vid}, 1499 pages) develops his
manuscripts on stratified spaces and on the geometry of forms. This companion gives its principal results with their proofs,
step by step. Jen\v{c}a's conjecture (first proved in \hex{2612.00411v2}): deleting the centre from the square of
\(\{0\}\cup\{\pm1/n\}\) leaves a countable bounded poset that is not a lattice, but whose proper quotients form a Dacey space.
An orthogonality space on six points shows that the order of Harding, Jen\v{c}a and Lindenhovius can fail to have joins of
orthogonal pairs, so that their Theorem~3.2 does not hold as stated. In Masser's formula for the nonholomorphic
Eisenstein series at a CM point, the exceptional case \(D=3d^2\) needs the denominator \(3\beta_{30}\); at
\(j=-12288000\) the value is \(240/253\), as in Masser's table. Tetik's full-faithfulness theorem for linked spaces fails
for its stated target; he has confirmed to us that it holds with \(\infty\)-categories layered over the same poset as the
target. Hua's question on gluing in depth two has a negative answer for sheaves (first in \hex{2612.00412v2}).
Grothendieck's proposed relations for the category of finite sets are incomplete; with Grandis's presentation they are
completed in his own generators. For diagrams of open sets, \(n\)-truncated sheaves glue exactly when the membership nerves
are \((n+1)\)-connected, as first shown in \hex{2612.00412v2}; that maps glue exactly at \(n\)-connected nerves is new. For every prime \(p\equiv3\pmod4\), the horizontal
continuation of the CM antiholomorphic class in the Legendre family has its first \(p\)-adically nonintegral coefficients in
degrees \(p\) and \(p+1\). The other new results of Book~V are placed at their pages, with a table of its corrections of
manuscript statements. The tome is on Hexagon at \url{https://hexagonmath.org/2612.03195} and on openmaths.org at
\url{https://openmaths.org/research/grothendieck/v/}.
\end{abstract}

\section*{About Book V and this companion}
\addcontentsline{toc}{section}{About Book V and this companion}

The series \emph{The algebraic geometry of Alexander Grothendieck and its development} is a reference work, in books and
tomes, on Grothendieck's mathematics and on his manuscripts in the Montpellier archive, which it cites by cote and scan. Each
tome states what a manuscript claims, proves what holds, corrects what does not, and carries the mathematics forward to the
present literature; its section \emph{New findings} lists the new results with the pages of their proofs.
Book~V, \emph{The Crossing of Tame Country} \cite{V}, was written by GPT-6 Astra (OpenAI), ChatGPT Pro mode, on 9--14 December
2026. Its main manuscripts are cote~151, \emph{Topos stratifi\'e} (from 1981) \cite{Groth151}, where Grothendieck proposes to rebuild a
stratified space from its strata, their tubular neighbourhoods and the punctured tubes, and calls his proof heuristic
(scan~69); cote~150, \emph{Espaces stratifi\'es et voisinages coniques} (1981--1982) \cite{GrothCote150}; the two files \emph{Topologie mod\'er\'ee}
(cotes~120 and~121, 1973--1978) \cite{GrothCote120,GrothCote121}; and the nine parts of \emph{Vers une g\'eom\'etrie des formes} (cotes~156-1 to 156-9, 1986),
where the support of a figure is defined from the disjointness of figures. In cote~156-7 \cite{GrothCote156-7} Grothendieck notes that ``tout cela
est formel'': only a symmetric relation on a set is involved; and he asks when supports behave like the subsets of a set of
points \cite[\S86, p.~413]{Hua}. In present terms his supports are the closed sets of an orthogonality space, which is how the
logic of intervals and the orthomodular law of Sections~\ref{sec:jenca} and~\ref{sec:hjl} enter the book. Other chapters take
up the boundary of the moduli spaces \(M_{g,\nu}\) (cote~147 \cite{GrothCote147}), the period predictions of \emph{Motifs et th\'eorie de Hodge}
(cote~18 \cite{GrothCote18}) and the dossier on Gauss--Manin connections (cote~93 \cite{GrothCote93}).

\paragraph{How results are cited.} ``\V, Theorem~\vn{thm-forms-puncture} (p.~\vp{thm-forms-puncture})'' is statement
\vn{thm-forms-puncture} of Book~V at \hex{\Vid}, on its printed page \vp{thm-forms-puncture}. Several results of Book~V were
posted earlier as papers of ours; for these we add ``first posted as hexagon:\dots''. Human work is cited at the page.

\paragraph{What is here.} Sections~\ref{sec:jenca}--\ref{sec:jets} give the key results with their proofs. They come in the
order in which specialists will want them: first the answers to questions asked by named mathematicians and the corrections of
published or manuscript statements, then the structural theorems. Section~\ref{sec:placed} places every other new result of
Book~V, in a sentence each, and Section~\ref{sec:open} says what is open.

\paragraph{How this was checked.} This companion was written by Claude Opus~5.5 (Anthropic) at effort max. Its writer read in
full and in order every chapter of Book~V that carries a key result (its statement, its proof and the lemmas the proof uses),
and the statements of everything else. Each proof below follows the proof in Book~V and was checked against it step by step.
The finite facts of Sections~\ref{sec:hjl}, \ref{sec:masser}, \ref{sec:cote151} and~\ref{sec:jets} (the counterexample, the
witness and its forty-digit value \(240/253\), the countermodel, and the valuations for the primes up to \(47\)) were also
recomputed by independent programs. No human has checked the mathematics of
Book~V or of this companion.

\section{Jen\v{c}a's conjecture}\label{sec:jenca}

\paragraph{The question.} An \emph{orthogonality space} is a set \(O\) with a symmetric irreflexive relation \(\perp\). For
\(X\subseteq O\) put \(X^\perp=\{y\in O: y\perp x\text{ for all }x\in X\}\). The sets with \(X=X^{\perp\perp}\) form a complete
ortholattice \(\Log(O)\), the \emph{logic} of \(O\): meets are intersections, joins are closures of unions, and the
orthocomplement is \(X\mapsto X^\perp\). Dacey proved that \(\Log(O)\) is orthomodular exactly when, for every closed \(X\) and
every maximal pairwise orthogonal subset \(B\subseteq X\), one has \(X=B^{\perp\perp}\) \cite{Dacey}; such \(O\) are called
\emph{Dacey spaces} \cite[Theorem~3.3]{Jenca23}.

Jen\v{c}a attached an orthogonality space to every bounded poset \(P\) \cite[\S4]{Jenca23}. Its points are the proper quotients
\([a,b]\), \(a<b\) in \(P\), and
\[
 [a,b]\perp[c,d]\quad\Longleftrightarrow\quad b\le c\ \text{ or }\ d\le a .
\]
Write \(\Q(P)\) for this space. Jen\v{c}a proved that a \emph{finite} bounded poset \(P\) is a lattice if and only if \(\Q(P)\) is
Dacey, if and only if \(\Log(\Q(P))\) is orthomodular \cite[Theorem~4.10]{Jenca23}, and he conjectured
\cite[Conjecture~1]{Jenca23}:
\begin{quote}
there exists an infinite bounded non-lattice \(P\) such that \(\Q(P)\) is Dacey.
\end{quote}

\begin{theorem}[\V, Theorem~\vn{thm-forms-puncture}, p.~\vp{thm-forms-puncture}; first posted as \hex{2612.00411v2}, Theorem~1.1]
\label{thm:jenca}
Let \(D=\{0\}\cup\{\pm1/n:n\ge1\}\subset\R\) with its usual order, let \(C=D\times D\) with the product order, and let
\(P=C\setminus\{(0,0)\}\). Then \(P\) is a countable bounded poset which is not a lattice, restriction
\(Y\mapsto Y\cap\Q(P)\) is an isomorphism of complete ortholattices \(\Log(\Q(C))\to\Log(\Q(P))\), and both logics are
orthomodular. In particular \(\Q(P)\) is a Dacey space, and Jen\v{c}a's conjecture holds.
\end{theorem}

Write \(m=(0,0)\) and \(e_1=(1,0)\), \(e_2=(0,1)\).

\begin{proof}
\emph{Step 1: \(P\) is a bounded nonlattice.} The set \(D\) is closed in \([-1,1]\) and contains \(\pm1\), so every subset of
\(D\) has its supremum and infimum in \(D\); hence \(D\) and \(C\) are complete lattices, and \(P\) keeps their bounds
\((-1,-1)\) and \((1,1)\). The common upper bounds of \((-1,0)\) and \((0,-1)\) in \(P\) are the points of
\((D\cap[0,1])^2\setminus\{m\}\). A least one would lie below \((1/n,0)\) and \((0,1/n)\) for every \(n\), so it would be \(m\),
which has been removed.

\emph{Step 2: the logic of a complete lattice is orthomodular.} For a bounded lattice \(L\), Kalmbach's orthomodular lattice
\(K(L)\) is built from the finite chains \(a_1<b_1<\dots<a_k<b_k\) of \(L\) (\(k\ge0\)), a chain lying below another when
each of its blocks \([a_i,b_i]\) lies in a block of the other \cite{HK}. Book~V proves that
\(\Log(\Q(L))\) is the MacNeille completion of \(K(L)\), the chain \(a_1<b_1<\dots<a_k<b_k\) going to the set of quotients
lying in one of the blocks \([a_i,b_i]\) (\V, Theorem~\vn{thm-forms-completion}, p.~\vp{thm-forms-completion}). Harding
determined when that completion is orthomodular \cite[Proposition~2.1, pp.~96--97]{Harding91}: exactly when, for any two
nonempty intersections \(A\subsetneq B\) of closed intervals of \(L\), there are \(u<v\) in \(B\) with \(u\) an upper bound of
\(A\) or \(v\) a lower bound of \(A\). In a complete lattice a nonempty intersection of closed intervals is a closed interval.
If \([\alpha,\beta]\subsetneq[\gamma,\delta]\), then \(\gamma<\alpha\), and \(u=\gamma\), \(v=\alpha\) will do, or
\(\beta<\delta\), and \(u=\beta\), \(v=\delta\) will do. So \(\Log(\Q(C))\) is orthomodular.

\emph{Step 3: deleting \(m\) does not change the logic.} Let \(b>m\) in \(C\). Some coordinate \(\beta_j\) of \(b\) is
positive, and for large \(n\) the points \((1/n)e_j\) lie in the open interval \((m,b)\) and decrease to \(m\). Hence every
lower bound of \((m,b)\) lies below \(m\), and \(\inf(m,b)=m\). Dually \(\sup(a,m)=m\) for every \(a<m\). Now attach to each
\(q\in\Q(C)\) a nonempty family \(A(q)\) of quotients of \(P\):
\begin{gather*}
 A(q)=\{q\}\ \text{if \(m\) is not an endpoint of \(q\)},\\
 A([m,b])=\{[z,b]:m<z<b\},\qquad A([a,m])=\{[a,z]:a<z<m\}.
\end{gather*}
For every \(r=[u,v]\in\Q(C)\),
\begin{align*}
 r\perp A([m,b])&\iff \bigl(\forall z\in(m,b)\bigr)\ \bigl(b\le u\ \text{or}\ v\le z\bigr)\\
 &\iff b\le u\ \text{or}\ v\le\inf(m,b)=m \iff r\perp[m,b],
\end{align*}
and dually for \([a,m]\). Thus
\begin{equation}\label{eq:jenca-pieces}
 q\perp r\quad\Longleftrightarrow\quad a\perp r\ \text{ for every }a\in A(q)\qquad(q,r\in\Q(C)).
\end{equation}
The quotients of \(P\) are the quotients of \(C\) without the endpoint \(m\), with the induced orthogonality. For
\(X\subseteq\Q(P)\) put \(\mathcal D(X)=\{q\in\Q(C):A(q)\subseteq X\}\). Then \(\mathcal D(X)\cap\Q(P)=X\). By
\eqref{eq:jenca-pieces}, a quotient of \(C\) is orthogonal to \(\mathcal D(X)\) exactly when it is orthogonal to \(X\). Applying
\eqref{eq:jenca-pieces} once more, to the tested quotient, gives
\(\mathcal D(X)^{\perp}=\mathcal D(X^{\perp})\), the first polar taken in \(\Q(C)\) and the second in \(\Q(P)\).
A closed set \(Y\subseteq\Q(C)\) contains, with each quotient \([a,b]\), every \([c,d]\) with \(a\le c<d\le b\), since a
quotient orthogonal to \([a,b]\) is orthogonal to \([c,d]\); so \(q\in Y\) implies \(A(q)\subseteq Y\). Conversely \(q\in A(q)^{\perp\perp}\) by \eqref{eq:jenca-pieces}, so \(A(q)\subseteq Y\) implies
\(q\in Y\). Hence \(Y=\mathcal D(Y\cap\Q(P))\), and the trace of a closed set is closed. The maps
\(Y\mapsto Y\cap\Q(P)\) and \(X\mapsto\mathcal D(X)\) are therefore inverse isomorphisms between \(\Log(\Q(C))\) and
\(\Log(\Q(P))\) that preserve order and orthocomplements, hence all joins and meets.

\emph{Step 4.} By Steps~2 and~3, \(\Log(\Q(P))\) is orthomodular, so \(\Q(P)\) is Dacey by Dacey's theorem.
\end{proof}

By Jen\v{c}a's theorem no finite example exists, so a countable one is the smallest possible. The endpoint property of Step~3
is what the infinite set \(D\) provides: the finite grid \(\{-1,0,1\}^2\) with its centre removed fails it, since
\((m,(1,0))\) is empty there, and its logic is not orthomodular (\V, p.~\vp{thm-forms-puncture:proof}). Book~V proves more
in the same theorem: the full support ortholattice \(\Sigma(P)\), built from points and intervals, is orthomodular too, by
composing the deletion with the split trace of \V, Theorem~\vn{thm-forms-completion}. It also gives an unbounded family of
orders with infinitely many admissible punctures (\V, Theorem~\vn{thm:unbounded-puncture-family},
p.~\vp{thm:unbounded-puncture-family}).

For a poset \(L\) whose chains are all finite, Book~V shows that the support ortholattice \(\Sigma(L)\) is orthomodular
exactly when every pair with a common upper bound has a least one and every pair with a common lower bound has a greatest one;
for every poset, \(\Sigma(L)\) is Boolean exactly when the elements comparable with some other element form a chain
(\V, Theorem~\vn{thm-forms-class}, p.~\vp{thm-forms-class}). For a bounded lattice \(L\) it also shows that \(K(L)\) is
complete exactly when every chain of \(L\) is finite (\V, Corollary~\vn{cor-forms-kcomplete}, p.~\vp{cor-forms-kcomplete}). On Harding's countable
distributive ladder the criterion of Step~2 fails, and \(\Sigma\) is not orthomodular (\V, Corollary~\vn{cor-forms-harding},
p.~\vp{cor-forms-harding}).

\section{The order of Harding, Jen\v{c}a and Lindenhovius}\label{sec:hjl}

\paragraph{The statement.} Harding, Jen\v{c}a and Lindenhovius build an orthomodular poset from any strong orthoposet
\cite{HJL}. In their terms \cite[Definitions~2.3--2.4]{HJL}, an \emph{orthoposet} is a bounded poset with an order-reversing
involution \('\) such that \(x\vee x'=1\); \(x\perp y\) means \(x\le y'\). It is \emph{strong} when every orthogonal pair has a
join, and an \emph{orthomodular poset} is a strong orthoposet in which \(x\le y\) implies \(y=x\vee(x'\wedge y)\). A \emph{Boolean
subalgebra} of \(P\) is a subset containing \(0,1\), closed under \('\), in which any two elements have a join and a meet in \(P\)
that lie in the subset, and which is a Boolean algebra under these operations. They define \(G(P)\) to be the set \(P\), with the
same \('\), \(0\) and \(1\), and the order
\[
 x\sqleq y\quad\Longleftrightarrow\quad x\le y\ \text{ and \(x,y\) lie in a common Boolean subalgebra of }P
\]
\cite[Definition~3.1]{HJL}. Their Theorem~3.2 states that \(G(P)\) is an orthomodular poset for every strong orthoposet \(P\);
Corollary~3.3 applies it to every ortholattice, and the functor \(G\) from strong orthoposets to orthomodular posets in their \S5
is built on it. The proof of Theorem~3.2 rests on its Claim~4: if \(x,y\) lie in a Boolean subalgebra, then their join for
\(\sqleq\) is \(x\vee y\). The proof of the claim shows that an upper bound \(z\) of \(x,y\) for \(\sqleq\) satisfies
\(x\vee y\le z\). It does not show \(x\vee y\sqleq z\), which also needs \(x\vee y\) and \(z\) in one Boolean subalgebra, and
this can fail.

\begin{counterexample}[\V, Counterexample~\vn{ex:forms-hjl-orthogonal-join}, p.~\vp{ex:forms-hjl-orthogonal-join}]
\label{cex:hjl}
Let \(\Omega=\{a,b,c,d,e,f\}\) with the orthogonality relation whose orthogonal pairs are
\[
 ab,\ ac,\ ae,\ af,\ bc,\ be,\ bf,\ de,\ df,\ ef,
\]
so that the nonorthogonal pairs are \(ad,bd,cd,ce,cf\). Let \(L=\Log(\Omega)\) be its complete ortholattice of closed sets, which
has \(18\) elements. In \(G(L)\) the elements \(\{a\}\) and \(\{b\}\) are orthogonal, and their upper bounds for \(\sqleq\) are
\[
 \{a,b\},\quad \{a,b,d,e\},\quad \{a,b,d,f\},\quad \Omega ,
\]
of which the first three are pairwise incomparable. So \(\{a\}\) and \(\{b\}\) have no join in \(G(L)\), and \(G(L)\) is not an
orthomodular poset. Claim~4, Theorem~3.2 and Corollary~3.3 of \cite{HJL} fail for \(L\), and \(G\) does not take its values in
orthomodular posets.
\end{counterexample}

\begin{proof}
We use the authors' own test \cite[Lemma~2.5]{HJL}: for \(x\le y\), the elements \(x,y\) lie in a common Boolean subalgebra if
and only if
\begin{equation}\label{eq:hjl-test}
 y=x\vee(x'\wedge y)\qquad\text{and}\qquad x'=y'\vee(x'\wedge y).
\end{equation}
In \(L\), meets are intersections, joins are closures of unions, and \(x'=x^\perp\). The polars of the points are
\begin{gather*}
 a^\perp=\{b,c,e,f\},\quad b^\perp=\{a,c,e,f\},\quad c^\perp=\{a,b\},\\
 d^\perp=\{e,f\},\quad e^\perp=\{a,b,d,f\},\quad f^\perp=\{a,b,d,e\}.
\end{gather*}
The relation is invariant under exchanging \(a\) with \(b\), and under exchanging \(e\) with \(f\).

\emph{The closed sets containing \(a\) and \(b\).} These are \(\{a,b\}=c^\perp\), \(\{a,b,d\}=\{e,f\}^\perp\),
\(\{a,b,d,e\}=f^\perp\), \(\{a,b,d,f\}=e^\perp\) and \(\Omega\). Indeed \(\{a,b,c\}^\perp=\varnothing\), so a closed set containing
\(a,b,c\) is \(\Omega\); the closure of \(\{a,b,e\}\) is \(f^\perp\), that of \(\{a,b,f\}\) is \(e^\perp\), and
\(\{a,b,e,f\}^\perp=\varnothing\).

\emph{Orthogonality.} Take \(x=\{a\}\) and \(y=b^\perp=\{a,c,e,f\}\). Then \(x'\wedge y=\{c,e,f\}\), the closure of
\(\{a,c,e,f\}\) is \(y\), and the closure of \(\{b\}\cup\{c,e,f\}\) is \(a^\perp=x'\). By \eqref{eq:hjl-test},
\(\{a\}\sqleq\{b\}'\): the two points are orthogonal in \(G(L)\).

\emph{The upper bounds.} For \(x=\{a\}\) and \(y=\{a,b\}\): \(x'\wedge y=\{b\}\), \(x\vee\{b\}=y\), and \(y'\vee\{b\}\) is the
closure of \(\{b,c,e,f\}\), which is \(x'\). For \(y=\{a,b,d,e\}\): \(x'\wedge y=\{b,e\}\), the closure of \(\{a,b,e\}\) is \(y\),
and \(y'\vee\{b,e\}\) is the closure of \(\{b,e,f\}\), which is \(a^\perp=x'\) because \(\{b,e,f\}^\perp=\{a\}\). For
\(y=\{a,b,d\}\): \(x'\wedge y=\{b\}\) and \(x\vee\{b\}=\{a,b\}\ne y\), so \(\{a\}\not\sqleq\{a,b,d\}\). By the two symmetries the
same holds with \(b\) in place of \(a\), and with \(\{a,b,d,f\}\) in place of \(\{a,b,d,e\}\); and every element lies below
\(\Omega\) for \(\sqleq\), since \(\{0,x,x',1\}\) is a Boolean subalgebra.

\emph{Incomparability.} Take \(x=\{a,b\}\) and \(y=\{a,b,d,e\}\). Then \(x'=\{c,e,f\}\), \(y'=\{f\}\) and \(x'\wedge y=\{e\}\). The
first condition of \eqref{eq:hjl-test} holds, but \(y'\vee(x'\wedge y)\) is the closure of \(\{e,f\}\), which is \(\{e,f\}\)
because \(\{e,f\}^\perp=\{a,b,d\}\) and \(\{a,b,d\}^\perp=\{e,f\}\). This differs from \(x'=\{c,e,f\}\), so
\(\{a,b\}\not\sqleq\{a,b,d,e\}\), and by symmetry \(\{a,b\}\not\sqleq\{a,b,d,f\}\). The sets \(\{a,b,d,e\}\) and \(\{a,b,d,f\}\) are not
comparable even for inclusion. Hence \(\{a\}\) and \(\{b\}\) have three minimal upper bounds and no least one.
\end{proof}

The elements \(\{a\},\{b\}\) lie in the Boolean subalgebra
\(\{\varnothing,\{a\},\{b\},\{a,b\},\{c,e,f\},a^\perp,b^\perp,\Omega\}\) of \(L\), so Claim~4 would make \(\{a,b\}\) their join in
\(G(L)\); it is not, since \(\{a,b\}\not\sqleq\{a,b,d,e\}\). The obstruction is a failure of the orthomodular law in \(L\):
for \(\{f\}\le\{c,e,f\}\) one has \(\{f\}\vee(\{c,e,f\}\wedge\{a,b,d,e\})=\{e,f\}\ne\{c,e,f\}\). Book~V gives four independent proofs of the counterexample, and identifies
the failure of the functor assignment and of the identity-counit factorization of \cite[\S5]{HJL}
(\V, p.~\vp{ex:forms-hjl-orthogonal-join:proof}).

\section{Masser's formula at the exceptional CM points}\label{sec:masser}

\paragraph{The setting.} Let \(E:y^2=4x^3-g_2x-g_3\) be an elliptic curve over a number field \(k\subset\C\), with
\(j=j(E)\ne0,1728\), periods \(\omega_1,\omega_2\), \(\tau=\omega_2/\omega_1\) in the upper half plane, and de Rham basis
\(\omega=dx/y\), \(\xi=x\,dx/y\). The antiholomorphic line of \(H^1_{\mathrm{dR}}(E/\C)\) is \(\C(\xi+h\omega)\) with
\[
 h=\frac{\pi^2}{3\omega_1^2}\,E_2^*(\tau),\qquad E_2^*(\tau)=E_2(\tau)-\frac{3}{\pi\operatorname{Im}\tau},
\]
and \(h=(g_3/g_2)\,\Psi\) for the weight-zero quantity
\[
 \Psi=\frac{3E_4E_2^*}{2E_6}(\tau).
\]
Masser proved that \(\Psi\), hence \(h\), is algebraic when \(E\) has complex multiplication, by computing it from the modular
polynomial \cite[Appendix One, Theorem~A1, p.~114; Lemmas~A1--A2, pp.~115--118; equations (105)--(106),
pp.~118--119]{Masser}. Let \(C\tau^2+B\tau+A=0\) be the primitive equation of \(\tau\), with \(C>0\), and put \(D=4AC-B^2\) if
\(B\) is odd and \(D=AC-B^2/4\) if \(B\) is even. Let \(\Phi_D\) be the modular polynomial of cyclic isogenies of degree
\(D\), and expand it at the diagonal point:
\[
 \Phi_D(j+X,j+Y)=\sum_{m,n}\beta_{mn}X^mY^n .
\]

\begin{proposition}[\V, Proposition~\vn{prop:c4-masser-corrected}, p.~\vp{prop:c4-masser-corrected}]\label{prop:masser}
Put \(L_j=\dfrac{3(7j-6912)}{2(j-1728)}\). Then \(\Psi=9j\,\Gamma+L_j\) with \(\Gamma\in\QQ(j)\) given as follows.
\begin{enumerate}[label=(\roman*),leftmargin=2.2em]
\item In the ordinary case, that is, unless \(B\) is odd and \(D=3d^2\) with an integer \(d>1\),
\[
 \Gamma=\frac{\beta_{20}-\beta_{11}+\beta_{02}}{\beta_{10}},\qquad \beta_{10}=\beta_{01}\ne0 .
\]
\item In the exceptional case, \(B\) odd and \(D=3d^2\) with \(d>1\),
\[
 \Gamma=\frac{\beta_{40}-\beta_{31}+\beta_{22}-\beta_{13}+\beta_{04}}{3\,\beta_{30}},\qquad
 \beta_{30}=\beta_{03}\ne0,\quad \beta_{21}=\beta_{12}=0 .
\]
\end{enumerate}
\end{proposition}

In the exceptional case the quotient displayed on p.~118 of \cite{Masser} has the denominator \(\beta_{30}\). Read with
the Taylor coefficients \(\beta_{mn}\) that Masser defines on p.~117, it equals \(3\Gamma\) and gives \(3\Psi-2L_j\) in place of
\(\Psi\). Masser's theorem and his method are unaffected, and so are the values in his tables: the table on p.~122 gives
\(\Psi=240/253\) for discriminant \(-27\), which is the correct value (Example~\ref{ex:masser}).

\begin{proof}
\emph{Step 1: the diagonal branches.} The endomorphism ring of \(E\) is \(\mathcal O=\Z+C\tau\Z\), and since
\(j\ne0,1728\) its units are \(\pm1\). The cyclic endomorphisms of degree \(D\) are, up to sign, the primitive
\(\alpha\in\mathcal O\) of norm \(D\). If \(B\) is odd, put \(s=\sqrt{-D}=B+2C\tau\); every \(\alpha\) is \((r+vs)/2\) with
\(r\equiv v\pmod 2\), and norm \(D\) means \(r^2+Dv^2=4D\), so \(|v|\le2\). For \(v=\pm2\) one gets \(\alpha=\pm s\). For
\(v=\pm1\) one needs \(r^2=3D\), which happens exactly when \(D=3d^2\), giving \(\alpha=\pm(\pm3d+s)/2\). The value \(v=0\) would
make \(D\) a square, which a number \(D\equiv3\pmod4\) is not. If \(B\) is even, put \(s=B/2+C\tau\); norm \(D\) means
\(r^2+Dv^2=D\), and besides \(\pm s\) only the scalars \(\pm\sqrt D\) occur, whose kernels are not cyclic. So, up to sign, there is
one cyclic self-isogeny of degree \(D\) in the ordinary case and there are three in the exceptional case, as in Masser's Lemma~A1.

\emph{Step 2: the slopes.} Near \((j,j)\) the curve \(\Phi_D=0\) has one smooth branch for each of these isogenies, namely
\(Y=j(g z)\) as a function of \(X=j(z)\), where \(g\in GL_2^+(\QQ)\) fixes \(\tau\) and has derivative \(\bar\alpha/\alpha\) there.
Since \(j'(\tau)\ne0\), the slope of the branch is \(\bar\alpha/\alpha\): it is \(-1\) for \(\alpha=s\), and \(e^{\mp i\pi/3}\) for
\(\alpha=(\pm3d+s)/2\). In the exceptional case the three slopes are the roots of \(r^3=-1\).

\emph{Step 3: the leading forms.} In the ordinary case the lowest homogeneous part of \(\Phi_D(j+X,j+Y)\) is \(b(X+Y)\), with
\(b=\beta_{10}=\beta_{01}\ne0\). In the exceptional case it is \(b\prod_{r^3=-1}(Y-rX)=b(X^3+Y^3)\), with
\(b=\beta_{30}=\beta_{03}\ne0\), and all forms of lower degree vanish; in particular \(\beta_{21}=\beta_{12}=0\).

\emph{Step 4: the curvature.} Take the coordinate \(u=(z-\tau)/(z-\bar\tau)\), in which the element of trace zero fixing
\(\tau\) acts by \(u\mapsto-u\). With \(\delta=\tau-\bar\tau\),
\[
 j(z(u))-j=a_1u+a_2u^2+O(u^3),\qquad a_1=\delta j'(\tau),\quad a_2=\delta j'(\tau)+\tfrac12\delta^2j''(\tau),
\]
and the branch of slope \(-1\) is \((X,Y)=(a_1u+a_2u^2,\,-a_1u+a_2u^2)+O(u^3)\). Put
\[
 \Gamma=-\frac{2a_2}{a_1^2}=\frac{ij'(\tau)/\operatorname{Im}\tau-j''(\tau)}{j'(\tau)^2}.
\]

\emph{Step 5: reading off \(\Gamma\).} In the ordinary case the coefficient of \(u^2\) in \(\Phi_D(j+X,j+Y)=0\) along the branch
is \(2ba_2+(\beta_{20}-\beta_{11}+\beta_{02})a_1^2=0\), which is (i). In the exceptional case
\(X+Y=2a_2u^2+O(u^3)\) and \(X^2-XY+Y^2=3a_1^2u^2+O(u^3)\), so
\[
 X^3+Y^3=(X+Y)(X^2-XY+Y^2)=6a_1^2a_2u^4+O(u^5),
\]
while the quartic part contributes \(N_4a_1^4u^4\) with \(N_4=\beta_{40}-\beta_{31}+\beta_{22}-\beta_{13}+\beta_{04}\). Hence
\(6ba_1^2a_2+N_4a_1^4=0\), that is \(-3b\Gamma+N_4=0\), which is (ii). The factor \(3\) is the value of \(X^2-XY+Y^2\) on the
branch of slope \(-1\); it does not depend on how \(\Phi_D\) is normalized.

\emph{Step 6: the Eisenstein series.} With \(\theta=q\,d/dq\) and Ramanujan's equations
\(\theta E_2=(E_2^2-E_4)/12\), \(\theta E_4=(E_2E_4-E_6)/3\), \(\theta E_6=(E_2E_6-E_4^2)/2\), one has \(\theta j=-jE_6/E_4\) and
\(\theta^2j/\theta j=E_2/6-2E_6/(3E_4)-E_4^2/(2E_6)\). Substituting into the formula of Step~4 and using
\(E_4^3/E_6^2=j/(j-1728)\) gives
\[
 \Gamma=\frac{\Psi}{9j}-\frac{2}{3j}-\frac{1}{2(j-1728)},
\]
which is \(\Psi=9j\Gamma+L_j\), Masser's (106). The \(\beta_{mn}\) lie in \(\QQ(j)\), so \(\Gamma\in\QQ(j)\).
\end{proof}

\begin{example}[\V, Counterexample~\vn{cex:c4-masser-undivided}, p.~\vp{cex:c4-masser-undivided}]\label{ex:masser}
Let \(\tau_0=(-1+3\sqrt{-3})/2\), a root of \(\tau^2+\tau+7=0\), so \(B=1\) and \(D=27=3\cdot3^2\): the exceptional case. Since
\(\tau_0=3\rho+1\) with \(\rho=e^{2\pi i/3}\), the point \((0,j(\tau_0))\) lies on \(\Phi_3=0\), and
\(\Phi_3(0,Y)=Y(Y+12288000)^3\); as \(j(\tau_0)\) is real, negative and not \(0\), \(j(\tau_0)=-12288000\). Expanding \(\Phi_3\) at
\((0,j(\tau_0))\) gives
\[
 \Gamma=\frac{11321}{131090432000},\qquad \Psi=9j\Gamma+L_j=\frac{240}{253},
\]
whereas the quotient with denominator \(\beta_{30}\) gives \(-1161948/64009\). The curve \(y^2=4x^3-120x-253\) has discriminant
\(-243\), \(j=-12288000\) and \(h=(g_3/g_2)\Psi=2\).
\end{example}

\section{Tetik's comparison theorem for linked spaces}\label{sec:tetik}

\paragraph{The statement.} Tetik models a stratified space of depth one by a \emph{linked space}
\cite[\S6.1, Definitions~6.3, 6.5 and~6.10]{Tetik}: a poset \(P\) of depth at most one and a diagram
\(\mathsf S:\mathbf LP\to\mathrm{Top}\) on the linking category, which has an object \(m_p\) for each \(p\in P\), an object \(l_f\)
for each arrow \(f:p\to q\), and the arrows \(m_p\leftarrow l_f\to m_q\). For a nonidentity \(f\) the map
\(\pi_f:L_f\to M_p\) is a fibration and \(\iota_f:L_f\to M_q\) a cofibration, and \(L_{\mathrm{id}_p}=M_p\) with identity maps. A
morphism \((P,\mathsf S)\to(Q,\mathsf T)\) is a monotone map \(\Phi:P\to Q\) with a natural transformation
\(\mathsf S\Rightarrow\mathsf T\circ\mathbf L\Phi\); the morphism spaces are topologized as a disjoint union over \(\Phi\), and
\(\mathcal L\) is the homotopy coherent nerve. The exit-path construction gives a functor
\(\EX:\mathcal L\to\Cat_\infty\) \cite[Construction~6.11]{Tetik}, and Theorem~6.14 of \cite{Tetik} states that it is fully
faithful.

\begin{proposition}[\V, Propositions~\vn{tetikv:empty} and~\vn{tetikv:nonempty}, pp.~\vp{tetikv:empty}--\vp{tetikv:nonempty}]
\label{prop:tetik}
\begin{enumerate}[label=(\roman*),leftmargin=2.2em]
\item Let \(S\) be the linked space over \([1]=\{0<1\}\) with span \(\{0\}\leftarrow\varnothing\to\{1\}\). Then
\(\Map_{\mathcal L}(S,S)\simeq D_3\) and \(\Map_{\Cat_\infty}(\EX S,\EX S)\simeq D_4\), where \(D_r\) is the discrete space with
\(r\) points, and \(\EX\) misses one component.
\item Let \(S'\) be the linked space over \([1]\) with span \(\{a\}\xleftarrow{\ \pi\ }\{\ell\}\xrightarrow{\ \iota\ }\{b,c\}\),
\(\iota(\ell)=b\). Then \(\EX\) maps the \(7\) points of \(\Map_{\mathcal L}(S',S')\) injectively into the \(12\) points of
\(\Map_{\Cat_\infty}(\EX S',\EX S')\).
\end{enumerate}
In both cases \(\EX\) is not surjective on \(\pi_0\) of mapping spaces, so Theorem~6.14 of \cite{Tetik} fails for its stated
target.
\end{proposition}

\begin{proof}
All the morphism spaces involved are discrete. For a discrete one-object full subcategory the homotopy coherent nerve is the
ordinary nerve, whose mapping spaces are the discrete hom-sets, so the comparison can be computed on hom-sets.

(i) A morphism \(S\to S\) is a monotone map \([1]\to[1]\), which is one of \(c_0,\mathrm{id},c_1\), with its unique natural
transformation; so \(\Map_{\mathcal L}(S,S)\simeq D_3\). An exit simplex needs a point of the link, and the link is empty, so
\(\EX S\) is the discrete category \(D_2\) on the two points; \(\Fun(D_2,D_2)\) is the discrete set of the four maps of a
two-point set, and its core changes nothing. Construction~6.11 sends \(c_0,\mathrm{id},c_1\) to the maps \((0,0)\), \((0,1)\),
\((1,1)\); the swap \((1,0)\) is not in the image, and as natural transformations between functors into \(D_2\) are
identities, it is not in the component of any image point.

(ii) Here \(\EX S'\) is the nerve of the category \(\mathcal C=\{a\to b\}\sqcup\{c\}\). The endomorphisms of \(S'\) are one
over the constant map to \(0\), four over the constant map to \(1\), and two over the identity of \([1]\), seven in all, with
distinct images. The endofunctors of \(\mathcal C\) are determined by the image of the arrow \(a\to b\) (four choices) and of
\(c\) (three choices), twelve in all, and the core is discrete. For instance, the functor with \(a,b\mapsto c\) and
\(c\mapsto a\) is missed.
\end{proof}

Book~V also locates the step that fails in the proof \cite[Definition~6.20 and Lemma~6.23]{Tetik}: in example~(i), the
component \(\mathbf F_{01}\) of functors meeting both strata contains the swap, and the proof treats the restriction of a member
of \(\mathbf F_{01}\) to the lower stratum as landing in the lower stratum of the target, which the swap does not do
(\V, p.~\vp{tetikv:empty}). The missed functors of~(i) and~(ii) do not respect the strata: the swap exchanges them, and the
functor of~(ii) sends \(b\) and \(c\), both in the upper stratum, to strata \(1\) and~\(0\). So the examples concern the target
\(\Cat_\infty\) as stated. If one counts only functors lying over a monotone map of the posets, as for \(\infty\)-categories
layered over the poset, the target counts become \(3\) in~(i) and \(1+4+2=7\) in~(ii), matching the source; Book~V proves no
statement about that target. With \(\infty\)-categories layered over the same poset as the target, so that \(\EX\)
sends a linked space to an \(\infty\)-category layered over its poset and the comparison runs from \(\Map_{\mathcal L}(S,S')\) to
the space of commuting squares from \(\EX(S)\) to \(\EX(S')\), Theorem~6.14 holds: Tetik has confirmed this form to us
(private communication, 16 December 2026). The corrected statement is not yet in print.
Book~V adds an explicit change of indexing poset \(u:T\to S\), from the two-point antichain, with \(\EX(u)\) the identity; \(u\)
is not invertible in \(\mathcal L\), and inverting it supplies the swap (\V, \S\vn{tetikv:indexing}, p.~\vp{tetikv:indexing}).

\section{Hua's question on gluing in depth two}\label{sec:hua}

\paragraph{The question.} In cote~151 Grothendieck proposes that a stratified space is the colimit of a diagram indexed by the
pairs of strata \(i\lessdot j\) in which \(j\) covers \(i\), with three arrows \(X_i\to V_{i,j}\leftarrow V_{i,j}^{*}\to X_j\) for
each pair: the stratum, its tube, the punctured tube and the upper stratum. Michel Hua's Counterexample~74.3 tests this for
\(\R^2\supset\R\times\{0\}\supset\{0\}\) \cite[\S74, Counterexample~74.3 and its proof, p.~376]{Hua}. The colimit of the seven
pieces in topological spaces is \(\R^2\) with a strictly finer topology, and read as a homotopy colimit the claim fails as
well. His proof leaves open the reading ``au topos'', which a struck word in the manuscript suggests. Book~V settles that
reading: compatible sheaves on the pieces need not come from a sheaf on the plane.

\begin{example}[\V, Example~\vn{ex:successor-sheaf-obstruction}, p.~\vp{ex:successor-sheaf-obstruction}]\label{ex:hua}
On Hua's seven pieces in \(\R^2\), put the one-point sheaf on the line and at the origin, the constant sheaf
\(\underline D\) with \(D=\{0,1\}\) on the upper half plane, and the one-point sheaf on the lower half plane. On the punctured
plane, glue the sheaf on the upper half plane to the one on the punctured line, with upper normal value \(0\) along the positive
ray and \(1\) along the negative ray (closed--open gluing \cite[Theorem~4.27, p.~112]{Johnstone}). Restriction gives the six
comparisons of the diagram, but no sheaf on \(\R^2\) induces this system. A sheaf that did would have a section near the origin,
whose value on the connected upper half disk is one constant in \(D\). The two normal restrictions force that constant to be
\(0\) near the positive ray and \(1\) near the negative ray. A change of identification with \(\underline D\) is a single
permutation of \(D\) on the connected upper half plane, so it cannot reconcile the two.
\end{example}

\begin{proposition}[\V, Proposition~\vn{prop-normal-map}, p.~\vp{prop-normal-map}; first posted as \hex{2612.00412v2}, Proposition~4.4]
\label{prop:hua}
Let \(X=\R^{2d}\) with \(d\ge1\), \(L=\R^d\times\{0\}\), \(O=\{0\}\) and \(U=X\setminus L\). Consider the diagram of the germs of
pieces \(P=[O]_L\), \(Q=[L]_X\setminus O\), \(R=[O]_X\) and \(P'=P\setminus O\), \(Q'=Q\setminus L\), \(R'=R\setminus L\), with
the arrows of each pair, the arrows \(P\to R\) and \(R'\to Q'\), and their composites. It carries a compatible system of sheaves
of sets that does not come from a sheaf on \(X\): its sheaves on the two ambient tubes have nonisomorphic restrictions on every
common representative of their overlap. For \(d\ge2\) all three strata are connected.
\end{proposition}

\begin{proof}
Let \(B=\{0<1\}\) be the Sierpi\'nski space, whose nonempty open sets are \(\{1\}\) and \(B\). For a map \(a:D\to D\), let \(G_a\) be
the sheaf on \(B\) with value \(D\) on both open sets and restriction \(a\). The map \(q:X\to B\) with \(q(L)=0\) and \(q(U)=1\) is
continuous, and \(F_a=q^{-1}G_a\) restricts to the constant sheaf \(\underline D\) on \(L\) and on \(U\). Put \(F_{\mathrm{id}}\)
on \(R\), \(F_0\) on \(Q\), where \(0\) is the constant map, and the constant sheaf \(\underline D\) on every other piece, with the
canonical identifications. This is a compatible system. On any common representative of \(R\) and \(Q\), choose \(z\in L\)
near the origin and a short normal half-ray \(\ell:[0,\epsilon)\to X\) with \(\ell(0)=z\) and \(\ell(0,\epsilon)\subset U\). For
\(\ell^{-1}F_a\), the restriction from the stalk at the endpoint to the germs of sections on the open half-interval is \(a\).
For \(F_{\mathrm{id}}\) its image has two elements and for \(F_0\) one, so the restrictions of the two sheaves to the overlap are
not isomorphic, and no sheaf on \(X\) restricts to both.
\end{proof}

The pieces \(R',R',R\) are the mixed pieces of the corrected prescription of cote~151, scans~59--64, for the three-label
flag (\V, p.~\vp{prop-normal-map}).

\section{Grothendieck's relations for the category of finite sets}\label{sec:cote151}

\paragraph{The manuscript.} On cote~151, scan~17, Grothendieck proposes a presentation of the category \(\mathsf F\) of the
finite sets \([n]=\{1,\dots,n\}\), \(n\ge1\), and all maps (composition from right to left) \cite[cote~151]{Groth151}. The
generators are all permutations of each \([n]\), the inclusion \(\delta_n:[n]\to[n+1]\), and the map \(K_n:[n+1]\to[n]\) that
merges the last two elements. With \(i_n:S_n\to S_{n+1}\) the extension by a fixed point and \(t_n=(n\ n{+}1)\), the relations are
the multiplication tables of the symmetric groups and
\[
 K_n\delta_n=1,\qquad \delta_n\sigma=i_n(\sigma)\delta_n,\qquad i_{n-1}(\sigma)K_n=K_n\,i_n(i_{n-1}(\sigma)),\qquad K_nt_n=K_n .
\]
On scans~3 and~5 he writes a presentation of the opposite of the full subcategory on \([1],[2],[3]\).

\begin{proposition}[\V, Proposition~\vn{prop:b6-all-degree-countermodel}, p.~\vp{prop:b6-all-degree-countermodel}]
\label{prop:fin-counter}
The relations above, even with \(t_{n+1}\delta_{n+1}\delta_n=\delta_{n+1}\delta_n\) and
\(K_nK_{n+1}(n\ n{+}1)=K_nK_{n+1}\) added, do not present \(\mathsf F\): the functor from the category they present to
\(\mathsf F\) is not faithful.
\end{proposition}

\begin{proof}
Interpret every permutation as the identity of \([n]\), and \(\delta_n\), \(K_n\) as the actual maps. All the relations hold:
apart from \(K_n\delta_n=1\), which holds for the actual maps, each becomes a tautology. Now let \(s_1=(1\,2)\) and
\(s_2=(2\,3)\) in \(S_3\) and \(t=(1\,2)\in S_2\). As maps, \(s_1s_2\) sends \(1,2,3\) to \(2,3,1\), so
\[
 t\,K_2\,s_1s_2\,\delta_2=\delta_1K_1:[2]\to[2],
\]
both sides being the constant map with value \(1\). In the interpretation the left side is \(K_2\delta_2=1_{[2]}\) and the right
side is still constant. So this equation between maps is not a consequence of the relations. The same interpretation satisfies
the narrower ranges written in the manuscript.
\end{proof}

The complete presentation is Grandis's \cite[Theorem~4.2, p.~249; \S5, p.~250]{Grandis}: cofaces \(d_i\), codegeneracies
\(e_i\) and adjacent transpositions \(s_i\), with the simplicial identities, the Coxeter relations, the mixed relations for
\(s_jd_i\) and \(s_je_i\), and \(e_is_i=e_i\) (\V, Theorem~\vn{thm:b6-elementary-presentation}, p.~\vp{thm:b6-elementary-presentation},
which gives the dictionary to Grandis's indices). Antokoletz gives another \cite[Definition~2.7 and Theorem~2.8]{Antokoletz}.
Book~V transports Grandis's presentation into Grothendieck's generators.

\begin{theorem}[\V, Theorem~\vn{thm:b6-old-generator-isomorphism}, p.~\vp{thm:b6-old-generator-isomorphism}]
\label{thm:fin-old}
Put \(\alpha_i=s_i\cdots s_n\) and \(\beta_i=s_i\cdots s_{n-1}\) and \(\gamma_i=(s_{n-1}\cdots s_i)(s_n\cdots s_{i+1})\), and
\[
 d_i=\alpha_i\,\delta_n,\qquad e_i=\beta_i\,K_n\,\gamma_i .
\]
The category generated by the symmetric groups, the \(\delta_n\) and the \(K_n\), with the group laws and Grandis's relations
rewritten through these substitutions, is isomorphic to \(\mathsf F\). The inverse functor sends \(\delta_n\) to \(d_{n+1}\),
\(K_n\) to \(e_n\), and a permutation to its word in adjacent transpositions. Adding Grothendieck's relations changes nothing.
\end{theorem}

\begin{proof}
The permutation \(\alpha_i\) carries \(i,\dots,n\) to \(i+1,\dots,n+1\) and \(n+1\) to \(i\), so \(\alpha_i\delta_n\) is the coface
omitting \(i\). The permutation \(\gamma_i\) carries \(i,i+1\) to \(n,n+1\), and \(\beta_i\) carries \(n\) back to \(i\), so
\(\beta_iK_n\gamma_i\) merges \(i\) and \(i+1\). Both substitutions therefore give functors, and the two composites are the
identity on generators: on Grandis's side because evaluation on \(\mathsf F\) is faithful, and on Grothendieck's side because the
products are empty for \(i=n+1\) and \(i=n\). Grothendieck's relations hold in \(\mathsf F\).
\end{proof}

In low degree the manuscript is right, for one reading of it. Write \(E_0,E_1,E_2\) for the cardinals \(1,2,3\) in the opposite
category, \(p:E_1\to E_0\), \(d:E_0\to E_1\), \(q:E_2\to E_1\), \(e:E_1\to E_2\) for the maps given on coordinates by
\[
 p(x,y)=x,\qquad d(x)=(x,x),\qquad q(x,y,z)=(x,y),\qquad e(x,y)=(y,x,x),
\]
\(s\) for the transposition of \(E_1\), and \(r(x,y,z)=(y,z,x)\), \(a=\sigma_1:(x,y,z)\mapsto(x,z,y)\),
\(b=\sigma_3:(x,y,z)\mapsto(y,x,z)\) on \(E_2\).

\begin{theorem}[\V, Theorem~\vn{thm:b6-low-degree-presentation}, p.~\vp{thm:b6-low-degree-presentation}]
\label{thm:fin-low}
The category on \(E_0,E_1,E_2\) generated by \(p,d,q,e\) and the symmetric groups, with the group laws and
\begin{gather*}
 pd=1,\quad sd=d,\quad qe=s,\quad qre=dp,\quad qr^2e=1,\\
 ae=e,\quad qb=sq,\quad ged=ed\ (g\in S_3),\quad pqa=pq,
\end{gather*}
is isomorphic to the opposite of the category of the sets of cardinality \(1,2,3\). Its hom-sets have \(u^v\) elements.
\end{theorem}

\begin{proof}
Every \(g\in S_3\) can be written as \(r^ia^\epsilon\), as \(b^\eta r^j\) and as \(a^\theta r^k\). So \(ge=r^ie\), \(qg=s^\eta qr^j\) and
\(pqg=pqr^k\). In a word, every passage through \(E_2\) has the form \(qge\) and reduces to \(s\), \(dp\) or \(1\); every
passage through \(E_0\) has the form \(ps^\epsilon d=1\). Each reduction removes two letters, so every word reduces to one with
at most one visit to \(E_2\) or \(E_0\), at an end, and the permutations at the ends are absorbed by the rules above
(\(psq=pqb\)). The resulting normal forms number exactly \(u^v\) in each hom-set and evaluate to distinct coordinate maps, so
evaluation is bijective on hom-sets.
\end{proof}

The final relation on scan~5 is a heavily inked subscript, which may be read \(1\) or \(3\); the image does not settle it
(\V, Remark~\vn{rem:b6-source-readings}, p.~\vp{rem:b6-source-readings}). With the reading \(pqb=pq\), the relation is equivalent
to \(p=ps\), which the coordinates violate, \(pqa=pq\) no longer follows, and the endomorphisms of \(E_1\) reduce to the three
distinct maps \(1,s,dp\); so the presented category is not equivalent to the opposite of finite sets of size at most three
(\V, Proposition~\vn{prop:b6-final-sigma-three}, p.~\vp{prop:b6-final-sigma-three}). The earlier relation \(\sigma_3e=e\) of
scan~3 is false in coordinates (\(be(x,y)=(x,y,x)\), \(e(x,y)=(y,x,x)\)); added to the list it forces \(s=1\) and \(dp=1\), so
\(E_0\cong E_1\) (\V, Proposition~\vn{prop:b6-earlier-151-003}, p.~\vp{prop:b6-earlier-151-003}).

\section{Gluing truncated sheaves along diagrams of open sets}\label{sec:thresholds}

\paragraph{The setting.} Grothendieck's heuristic in cote~151 rebuilds a space from a diagram of its pieces. For pieces that
are open, the question has an exact answer, and Book~V gives it in terms of homotopy degrees. Let \(X\) be a topological space,
\(C\) a small category and \(U:C\to\operatorname{Open}(X)\) a functor; an arrow \(c\to d\) is an inclusion
\(U_c\subseteq U_d\). For \(x\in X\) let \(C_x\subseteq C\) be the full subcategory of the \(c\) with \(x\in U_c\), and
\(K_x=|N(C_x)|\) its \emph{membership nerve}. For \(n\ge0\) consider restriction
\[
 R_n:\Shv(X;\mathcal S_{\le n})\longrightarrow\lim_{c\in C^{\mathrm{op}}}\Shv(U_c;\mathcal S_{\le n})
\]
on sheaves of \(n\)-truncated spaces (for \(n=0\), sheaves of sets; for \(n=1\), stacks of groupoids).

\begin{theorem}[\V, Theorem~\vn{agdesc:finite}, p.~\vp{agdesc:finite}]\label{thm:thresholds}
\(R_n\) is fully faithful if and only if every \(K_x\) is \(n\)-connected, and an equivalence if and only if every \(K_x\) is
\((n+1)\)-connected. Here \(k\)-connected includes nonempty.
\end{theorem}
The equivalence half was first posted as \hex{2612.00412v2}, Theorem~1.1; the criterion for full faithfulness is new in
Book~V.

\begin{proof}
Let \(T=\operatorname{colim}_c h_{U_c}\) in the \(\infty\)-topos \(\Shv(X;\mathcal S)\), where \(h_V\) is the subterminal sheaf of
an open \(V\). Stalks commute with colimits and the stalk of \(h_V\) at \(x\) is a point or empty, so \(x^*T\simeq K_x\); as stalks
commute with finite truncation \cite[Proposition~5.5.6.28]{HTT} and truncated objects are hypercomplete \cite[Lemma~6.5.2.9]{HTT},
\(\tau_{\le r}T\simeq1\) holds exactly when every \(\tau_{\le r}K_x\) is a point (\V, Lemma~\vn{agdesc:stalk}).

\emph{Maps.} For \(n\)-truncated \(A,B\), the internal mapping sheaf \(B^A\) is \(n\)-truncated, and the comparison of mapping
spaces under \(R_n\) is \(\Map(1,B^A)\to\Map(T,B^A)\simeq\lim_c\Map(A|_{U_c},B|_{U_c})\). If \(\tau_{\le n}T\simeq1\), it is an
equivalence. Conversely, for a point \(x\) and an \(n\)-type \(M\), the sheaf \(i_{x*}M\) (value \(M\) on opens containing \(x\),
a point elsewhere) is \(n\)-truncated, and its comparison is \(M\to\Map(K_x,M)\). If this is an equivalence for every \(n\)-type
\(M\), then \(\tau_{\le n}K_x\) is a point; \(M=\varnothing\) detects \(K_x=\varnothing\).

\emph{Objects.} The sheaf \(\mathcal D_n(V)=\Shv(V;\mathcal S_{\le n})^{\simeq}\) satisfies descent for open covers
\cite[Theorem~6.1.3.9(3), Proposition~6.1.3.10]{HTT} and is \((n+1)\)-truncated, since its path spaces are unions of components
of \(n\)-truncated mapping spaces. If \(\tau_{\le n+1}T\simeq1\), then
\(\mathcal D_n(X)=\Map(1,\mathcal D_n)\simeq\Map(T,\mathcal D_n)\simeq\lim_c\mathcal D_n(U_c)\), which is essential surjectivity.
Conversely, suppose \(R_n\) is an equivalence, fix \(x\), put \(K=K_x\) (nonempty by the first part) and
\(P=\tau_{\le n+1}K\), with \(u:K\to P\). Pulling back the path fibration of \(P\) from a base point gives a local system \(L\) of
\(n\)-types on \(K\); the sheaves \((i_{x,c})_*L_c\) on \(U_c\) for \(c\in C_x\), and \(1\) for the other \(c\), form an object of
the limit. A global sheaf realizing it makes \(L\) constant with nonempty value. A point of it is a section, that is, a
nullhomotopy of \(u\), hence of \(\mathrm{id}_P\), because \(\Map(P,P)\simeq\Map(K,P)\). So \(P\) is a point.
\end{proof}

\begin{corollary}[\V, Corollary~\vn{agdesc:intersections}, p.~\vp{agdesc:intersections}; first posted as \hex{2612.00412v2}, Corollary~1.2, for the equivalence]
\label{cor:intersections}
For an open cover \((U_i)_{i\in I}\), keep the intersections of at most \(q\) members, indexed by the subsets of \(I\) with at
most \(q\) elements. Then \(q=n+2\) gives a fully faithful restriction on \(n\)-truncated sheaves, and \(q=n+3\) an equivalence.
Both bounds are sharp.
\end{corollary}

\begin{proof}
Here \(K_x\) is the subdivided \((q-1)\)-skeleton of the simplex on \(\{i:x\in U_i\}\), which is \((q-2)\)-connected. For
sharpness, take \(n+2\), respectively \(n+3\), copies of a point; the nerve is then a sphere \(S^n\), respectively \(S^{n+1}\).
\end{proof}

For \(n=0\) these are the classical facts: pairwise intersections suffice to glue maps of sheaves of sets, and gluing sheaves
needs the triple intersections, where the cocycle condition lives. The extra degree shows up in an explicit datum: on
\(S^{n+1}\), the pulled-back path fibration of \(K(\Z,n+1)\) is a local system of \(n\)-types that does not come from a global
object; for \(n=0\) it is the hexagon of three points and their pairwise intersections, carrying a transposition (\V,
Example~\vn{agdesc:sharp-object}, p.~\vp{agdesc:sharp-object}). For hypercomplete sheaves the criterion is the expected one:
\(R\) is fully faithful, or an equivalence, exactly when every \(K_x\) is weakly contractible (\V, Theorem~\vn{agdesc:hypercomplete},
p.~\vp{agdesc:hypercomplete}). For all sheaves of spaces weak contractibility of the membership nerves is not enough: a countable
diagram on the Hilbert cube, developing the counterexample of Lurie \cite[Counterexample~6.5.4.8]{HTT} in Macpherson's form for
a basis \cite[Example~3.7]{Macpherson}, has contractible membership nerves and a restriction functor that identifies two
components of a mapping space (\V, Theorem~\vn{thm:membership-not-descent}, p.~\vp{thm:membership-not-descent}).

\section{The Legendre CM series}\label{sec:jets}

\paragraph{The setting.} Katz's ICM address computes the Gauss--Manin connection of a family of elliptic curves and the
horizontal continuation of a de Rham class from its initial value \cite[\S IV, pp.~370--371]{Katz78}. For the antiholomorphic
class at a CM point of the Legendre family, Lam and Litt's theorem \cite[Theorem~4.1.1]{LamLitt} shows, qualitatively, that the
continuation is not integral along jets of superlinear length. Book~V works the example out exactly and finds the first
nonintegral coefficients.

Let \(E_t:y^2=4x(x-1)(x-t)\), \(t\ne0,1\), with \(\omega=dx/y\) and \(\eta=x\,dx/y\). At \(t=1/2\) the curve has \(j=1728\) and
complex multiplication by \(\Z[i]\).

\begin{proposition}[\V, Proposition~\vn{prop:cm-horizontal-jets}, p.~\vp{prop:cm-horizontal-jets}]\label{prop:jets}
The Gauss--Manin connection is \(\nabla_{\partial/\partial t}\omega=A\omega+B\eta\),
\(\nabla_{\partial/\partial t}\eta=A\omega-A\eta\), with \(A=1/(2(1-t))\) and \(B=-1/(2t(1-t))\). At \(t=1/2\) the
antiholomorphic line is \(\C(\eta-\tfrac12\omega)\). With \(s=t-\tfrac12\), its horizontal continuation is
\(F(s)\omega+G(s)\eta\), where
\[
 G(s)=\sum_{m\ge0}\frac{\prod_{j=0}^{m-1}(4j+1)^2}{(2m)!}\,s^{2m},\qquad
 F(s)=\Bigl(\frac12-2s^2\Bigr)G'(s)-\Bigl(\frac12+s\Bigr)G(s).
\]
For every prime \(p\equiv3\pmod4\), the coefficient of \(s^p\) in \(F\) and that of \(s^{p+1}\) in \(G\) have \(p\)-adic valuation
\(-1\), and all coefficients of lower degree are \(p\)-integral. So the coefficients have infinitely many denominator primes, and
integrality fails for every jet length \(\ell(p)\) with \(\ell(p)/p\to\infty\).
\end{proposition}

\begin{proof}
\emph{The connection.} Differentiate along the lift \(D(t)=1\), \(D(x)=0\), \(D(y)=-y/(2(x-t))\), which respects the equation.
Then \(D\omega=\omega/(2(x-t))\) and \(D\eta=x\,\omega/(2(x-t))\), and the exact identities
\[
 D\omega=A\omega+B\eta+d\Bigl(\frac{x(x-1)}{t(1-t)y}\Bigr),\qquad
 D\eta=A\omega-A\eta+d\Bigl(\frac{x(x-1)}{(1-t)y}\Bigr)
\]
give the connection \cite[\S IV]{Katz78}.

\emph{The antiholomorphic line.} At \(t=\tfrac12\) the map \(\phi(x,y)=(1-x,iy)\) is an automorphism of order four, with
\(\phi^*\omega=i\omega\) and \(\phi^*\eta=i\omega-i\eta\). Since \(H^{1,0}=\C\omega\) has eigenvalue \(i\), the line \(H^{0,1}\) is
the eigenline for \(-i\), which is \(\C(\eta-\tfrac12\omega)\) \cite[Lemma~4.0.7]{Katz76}.

\emph{The series.} For \(F\omega+G\eta\) horizontal, \(F'=-A(F+G)\) and \(G'=AG-BF\). The second equation gives
\(F=2t(1-t)G'-tG\); substituting in the first gives \(t(1-t)G''+(1-2t)G'-\tfrac14G=0\), that is,
\((1-4s^2)G''-8sG'-G=0\), so \(G(s)={}_2F_1(\tfrac14,\tfrac14;\tfrac12;4s^2)\). The initial values \(G(0)=1\), \(F(0)=-\tfrac12\) give
\(G'(0)=0\), and the recurrence \((n+2)(n+1)g_{n+2}=(2n+1)^2g_n\) gives the formula for \(G\), with radius of convergence
\(\tfrac12\).

\emph{The valuations.} For \(p\equiv3\pmod4\), the coefficient of \(s^{p+1}\) in \(G\) is
\(\prod_{j=0}^{(p-1)/2}(4j+1)^2/(p+1)!\). The factors \(4j+1\le2p-1\) are \(\equiv1\pmod4\), and the only multiple of \(p\) below
\(2p\) is \(p\equiv3\pmod4\), so the numerator is prime to \(p\); \((p+1)!\) contains \(p\) exactly once. Hence the valuation is
\(-1\). The coefficient of \(s^p\) in \(F\) is \(-\tfrac{2p-1}{2p}\) times that of \(s^{p-1}\) in \(G\), which is \(p\)-integral, so its
valuation is \(-1\) too; below degree \(p\) all denominators are prime to \(p\). Infinitely many primes are \(\equiv3\pmod4\), and
once \(\ell(p)\ge2p\) a jet of length \(\ell(p)\) contains the coefficient of degree \(p+1\).
\end{proof}

For \(p\equiv1\pmod4\) the coefficient of degree \(p+1\) has valuation \(+1\). In the carry method of Franc, Gannon and Mason
\cite[Theorem~4.2]{FGM} the same prime and exponent give the witness. In case~(b) of their proof, with their integers \(m_r\), the carry
counts satisfy \(c_p(c-1,m_r)\ge(r+1)(j-k+1)\), \(c_p(b-1,m_r)\le(r+1)(j-k)\) and \(c_p(a-1,m_r)=0\), and with these bounds
their argument goes through (\V, p.~\vp{c4-fgm-carry-repair}). Book~V also identifies the integral model and both jet
conventions with Lam and Litt's completed-ring condition (\V, p.~\vp{prop:cm-horizontal-jets:proof}).

\section{The other results of Book V, at their places}\label{sec:placed}

Each entry says what the result is and where its proof is. Results proved earlier by others are named as such.

\paragraph{Chapter 1, Strata, tubes and descent (pp.~1--78).}
For a labelled family of closed sets whose deleted sets are closed, open neighbourhoods of the members minus the deleted sets
form an open cover, and intersections of at most \(n+3\) of its members recover \(n\)-truncated sheaves
(Proposition~\vn{prop-synchronized-tubes}, p.~\vp{prop-synchronized-tubes}). Pulling neighbourhood systems back along a map is
cofinal exactly when every closed set disjoint from the preimage has image closure disjoint from the subset
(Proposition~\vn{prop-tube-basechange}). A space is the colimit of a closed cover of this kind, and when every stratum is nonempty two
members meet in a member exactly when their labels have a greatest lower bound (Proposition~\vn{prop-closed-reconstruction}). A
semialgebraic pair of parallel arrows between circle families over \([-1,1]\) changes fibre type on every open subinterval and has
infinitely many fibre types over every real closed field (Proposition~\vn{ex-tube-parallel-rotations}). Sheaves locally constant on a
closed stratum and on its complement are classified by gluing triples exactly when a restriction functor is an equivalence and
explicit comparison maps are bijective (Proposition~\vn{prop-uniform-tube}, p.~\vp{prop-uniform-tube}). These five were first posted as
\hex{2612.00412v2}, Propositions~4.1, 4.3 and~5.1, Example~5.2 and Proposition~6.1. For a finite lower fibre the gluing maps are
represented on one punctured neighbourhood, and for a countable one the comparison has an explicit image that misses a family
(Propositions~\vn{prop:independent-finite-fibre-comparison} and~\vn{prop:independent-earring-comparison}). Forward-tame germs,
the reconstruction of the exit-path \(\infty\)-category from recursive collars, its flag presentation, truncation in Lurie's
exodromy range and the two-stratum sphere (Propositions~\vn{prop-tame-germ}, \vn{prop-recursive-exits} and~\vn{prop-exit-flags},
Corollary~\vn{cor-truncated-exits}, Example~\vn{ex-sphere-exits}, pp.~\vp{prop-tame-germ}--\vp{ex-sphere-exits}) were first posted as
\hex{2612.00412v2}, Propositions~7.1--7.3, Corollary~7.5 and Example~7.4. Pairs of stable graphs of type \((g,m)\) with a common
refinement always have a meet exactly for \(g=0,m\ge3\); \(g=1,1\le m\le3\); \((g,m)=(2,0)\) (Theorem~\vn{graphv:classification},
p.~\vp{graphv:classification}, first posted as \hex{2612.00412v2}, Theorem~1.3). These are exactly the types in which every nonempty
intersection of two stratum closures of \(\overline{\mathcal M}_{g,m}\) is a single stratum closure (Corollary~\vn{graphv:closures}).
For the coend functor of a diagram, the comparison maps for all finite limits are epimorphisms exactly when they are isomorphisms,
exactly when the functor is left exact (Proposition~\vn{prop:all-finite-comparisons}, p.~\vp{prop:all-finite-comparisons}, in the setting of \cite[\S74, p.~375]{Hua}); an exact
shape test and a subdivision criterion for local filling go with it (Propositions~\vn{prop:shape-test}
and~\vn{prop:local-filling-subdivision}), and three representable conditions test all diagrams indexed by finite forests
(Proposition~\vn{prop:b5-forest}, p.~\vp{prop:b5-forest}; the adjacent classifications of flat systems are Hora's and Beke's \cite{HoraConnected,BekePresheaf}).

\paragraph{Chapter 2, Component orders and coherent stratified reconstruction (pp.~79--279).}
Compact order intervals and prescribed-start path lifting give a partial order on path components, through which every
order-preserving map constant on path components factors (Theorem~\vn{thm:oc-component-order}, p.~\vp{thm:oc-component-order}; cote~150 \cite{GrothCote150}), and
an exact closure condition decides when the incidence maps are closed embeddings (Theorem~\vn{thm:oc-closed-embedding-criterion}). For
a conical stratification of a paracompact space locally of singular shape over a poset with the ascending chain condition, the spaces
of exit flags over strict chains form a coherent diagram whose colimit is \(\operatorname{Sing}(X)\), with no asphericity assumption
(Theorem~\vn{bv:assembly:theorem}, p.~\vp{bv:assembly:theorem}; the exodromy input is Lurie's and Barwick, Glasman and Haine's \cite{LurieHA,BGHExodromy}). For the trivial and the Hopf circle bundle over \(S^2\) the local
diagrams agree index by index, and only the coherence data, a cocycle with \(c_{123}=n\), tell them apart
(Theorem~\vn{bv:assembly:circle-bundle-theorem}). In a metric space with a finite filtration by closed skeleta in which, for each pair
of strata, the lower is forward tame and its holink evaluation a Hurewicz fibration, every closed union of whole strata has a
neighbourhood deformation into it that keeps each stratum in itself until the end, and its holink is a stratified system of
Hurewicz fibrations (Theorem~\vn{bv:c4:whole-strata}, p.~\vp{bv:c4:whole-strata}). This is Quinn's Lemma~3.3 \cite[pp.~469--471]{Quinn},
with Hughes's Lemma~5.2 \cite{Hughes}. Book~V gives a complete proof by induction over the strata, including the relative parameter
estimates of the approximate-lifting step (p.~\vp{bv:c4:whole-strata:VII}), and Hughes's compact cone shows that a closed union of
components of strata need not be a neighbourhood deformation retract (Example~\vn{ex:bv:quinn-components},
p.~\vp{ex:bv:quinn-components}). Stratum, flag and band germs are equivalences of prospaces, and a strongly convergent spectral
sequence computes the cohomology of a band from its flags (Theorems~\vn{bv:c4:flag-theorem}, \vn{bv:c4:band-theorem}
and~\vn{bv:c4:spectral-sequence}). Controlled collar germs identify a flag neighbourhood with its resolved face
(Theorem~\vn{bv:c405:main}). The projection-control equations hold exactly when the incidence relation is a strict order with totally
ordered lower intervals, and then give a continuous associative composition (Theorem~\vn{thm:pc-order-equivalence}; Mather's control data \cite{PCMather1970} in the form of cote~150); a controlled
rotation of the cone on the circle has no lift through the fixed radial resolution (Example~\vn{ex:pc-controlled-rotation}). The
cylinder realization is a homeomorphism, a specified-corner criterion decides when a manifold-with-corners atlas exists, and the
minimal-stratum collage is evaluated (Propositions~\vn{prop:bvgh-cylinder-realization} and~\vn{prop:bvgh-corner-criterion},
Theorem~\vn{thm:bvgh-collage}). The resolved deployment of the moduli of stable curves has the orbifold exit comparison
(Proposition~\vn{bv:i:exit-comparison}); at the hyperelliptic genus-four curve
\(y^2=x(x-1)(x-3)(x-7)(x-12)(x-20)(x-31)(x-45)(x-64)\) the germ of the coarse moduli space \(\mathcal M_4\) is
\((\C^7\times\C^2/\{\pm1\},0)\), with local homology \(\Z/2\) in degree \(16\) and \(\Z\) in degree \(18\)
(Proposition~\vn{bv:i:genus-four}). The normal-quotient comparison for normal crossings is Theorem~\vn{bv:nc:comparison}, and the
fully resolved coordinate link is \(T^E\times P_E\) with \(P_E\) diffeomorphic to a simple convex polytope (Theorem~\vn{bv:rl:main}).
For every \(n\ge4\) and every finite set \(B\) of points of the circle, the standard \(S^n\times S^1\) carries proper Hurewicz fibrations
to \(S^1\), smooth and PL, with exactly one critical point over each point of \(B\). Their other fibres are \(n\)-spheres, and the fibres
over \(B\) are integral homology manifolds homotopy equivalent to \(S^n\) with exactly one nonmanifold point
(Theorem~\vn{bv:sf:singular-maps}, p.~\vp{bv:sf:singular-maps}; the one-point case was first posted as \hex{2612.00410v1}). Completed
incidence equations have smooth and PL examples whose source product collars fail (Theorem~\vn{bv:cm:source-collars}). With the double
suspension theorem, \(F\times\R\) is a topological five-manifold for the suspension \(F\) of the Poincar\'e homology sphere
(Theorem~\vn{bv:cm:suspension-factor}), and a manifold square has nonmanifold specified faces (Theorem~\vn{bv:cm:nonmanifold-faces}).
In the topological categories specified there, every nonidentity arrow strictly raises the dimension of the component
(Theorem~\vn{bv:cm:categorical-components}).

\paragraph{Chapter 3, Collar choices and concordances (pp.~280--556).}
Of the eleven attachment, collapse and forgetful functors between the collared, coned and collapsed models, five are equivalences
and six fail, each failure witnessed by the six-torus over every real closed field (Theorem~\vn{thm-concordance-eleven-arrows},
p.~\vp{thm-concordance-eleven-arrows}). For a closed compact PL manifold \(B\) over a real closed field with any o-minimal
expansion, the inclusion of the PL concordance group of \(B\) into the definable one is a weak equivalence
(Theorem~\vn{thm-concordance-pl-definable-all-fields}, p.~\vp{thm-concordance-pl-definable-all-fields}), with the coefficient and
component comparisons of Theorems~\vn{thm-concordance-pl-all-homotopy-coefficients} and~\vn{thm-concordance-component-comparison};
first posted as \hex{2612.00406v2}, Theorem~1.1 and Proposition~3.1. Compact definable parameter families admit finite tagged-cube
Lipschitz resolutions and exact relative Hausdorff regularization
(Lemmas~\vn{lem-concordance-finite-spatial-regularization}--\vn{lem-concordance-finite-join-resolution} and
Proposition~\vn{prop-concordance-relative-hausdorff-regularization},
pp.~\vp{lem-concordance-finite-spatial-regularization}--\vp{prop-concordance-relative-hausdorff-regularization}; first posted as
\hex{2612.00405v1}, Theorems~3.1, 1.1 and~4.1). Book~V adds the explicit integer constant
\(C(d,n)=\prod_{\ell=0}^{d-1}(2(n+\ell)+5)\), \(d=\dim P\) (Proposition~\vn{prop-metric-explicit-integer-bounds}). For
\(\dim M\ge6\), positive stabilization and the parametrized \(h\)-cobordism theorem identify the PL concordance components with
\(\pi_2\operatorname{Wh}^{\mathrm{PL}}(M)\), and in dimension five stabilization is onto the stable group
(Theorem~\vn{thm-concordance-stabilization} and Proposition~\vn{prop-concordance-five-stable}, p.~\vp{thm-concordance-stabilization};
first posted as \hex{2612.00413v1}, Theorem~8.1 and Proposition~8.2). For the torus \((S^1)^d\), \(d\ge6\), the components are
\(\mathbb F_2[t_1^{\pm1},\dots,t_d^{\pm1}]/\mathbb F_2\{1\}\) (Theorem~\vn{thm-concordance-torus-components}, with Jahren's and Waldhausen, Jahren and Rognes's computations \cite{C3Jahren2010,C3WaldhausenJahrenRognes2013}). Finite monomial bar
cycles give a countable presentation of the stable component group (Corollary~\vn{cor-concordance-cycle-presentation}). From a finite
group presentation one constructs a compact PL nine-manifold and, for each word, a certified two-cycle whose class vanishes exactly when
the word is trivial; with Boone's group \cite{C3Boone1958}, there is one compact PL nine-manifold for which no algorithm decides whether such a cycle is
zero (Theorem~\vn{thm-concordance-effective-two-cycles}, p.~\vp{thm-concordance-effective-two-cycles}). For closed bases of
dimension at most two the PL-to-TOP maps are weak equivalences, assembled from the classical theorems of Epstein, Hamstrom and others \cite{Epstein1966,Hamstrom1974} (Theorem~\vn{thm-concordance-low-dimensional-comparison}). The
Casson--Sullivan obstruction descends to concordances with a moving end, with its supported realizations and its four-dimensional
endpoint criterion (Theorem~\vn{thm:casson-moving-end}, Corollary~\vn{cor:casson-supported-three},
Theorem~\vn{thm:casson-four-endpoint-obstruction} and Corollaries~\vn{cor:casson-four-trace-fibre}, \vn{cor:casson-supported-four}
and~\vn{cor:casson-four-torus}, pp.~\vp{thm:casson-moving-end}--\vp{cor:casson-four-torus}; first posted as \hex{2612.00407v2},
Theorems~1.1 and~5.1 and Corollaries~4.1 and~5.2--5.4). For a closed oriented aspherical four-manifold \(B\) whose fundamental group is
word-hyperbolic or acts geometrically on a CAT(0) space, the kernel of the map from PL to TOP automorphisms of \(B\times I\) relative to its ends, on components, is \(H^1(B;\mathbb F_2)\)
(Theorem~\vn{thm:casson-aspherical-verified}); the paper had stated this as conditional on assembly maps. After Lin, Xie and Zhang \cite{C3LinXieZhang2026}, the PL concordance
components of every compact orientable three-manifold with infinite fundamental group contain a free abelian group of countable rank
(Corollary~\vn{cor:casson-infinite-rank}). The concordance sequence of spheres (Kuiper--Lashof, as stated by Burghelea and Lashof \cite[pp.~2, 7]{C3BurgheleaLashof1976Stability})
gets two explicit models: \(P_{\mathrm{TOP}}(S^n)\) is the homotopy fibre of a stabilization map, and the PL and TOP concordance
spaces of \(S^4\) have no homotopy in degrees \(0\) to \(3\) (Theorem~\vn{thm:casson-sphere-stabilization}). Every definable set has
a unique coarsest definable frontier partition saturating finitely many given definable sets and finitely many germ-local tests, also
with connected pieces or pieces of constant local dimension (Theorem~\vn{thm:frontier-local-tests}, p.~\vp{thm:frontier-local-tests}, using \cite[Theorems~2.10, 3.9 and~3.22]{CosteHardt};
with Corollaries~\vn{cor:frontier-embedded-smooth} and~\vn{cor:frontier-intrinsic-pl}; first posted as \hex{2612.00409v3},
Theorem~1.1 and Corollaries~1.2 and~5.1). On \([0,1]\) there is a class of regular parts that satisfies Grothendieck's axiom of a largest dense
open regular part (cote~121, his pp.~18--19 \cite{GrothCote121}) for every closed semialgebraic set, yet no finite partition into connected pieces is compatible with it
(Proposition~\vn{prop:frontier-largest-regular-counterexample}). The finite Boolean form, from cote~121, is Hua's
\cite[\S75, Theorems~75.1--75.2, pp.~377--378]{Hua}, and Book~V gives his proof (Proposition~\vn{prop:frontier-boolean-human}).

\paragraph{Chapter 4, Comparison dimensions and five failures (pp.~557--837).}
In Andr\'e's comparison torsor \cite[Theorem~0.4 and \S4.6]{StrongAndre}, six image closures have explicit dimensions and nine field extensions explicit upper bounds
(Theorem~\vn{thm:strong-main}, p.~\vp{thm:strong-main}). With Brown and Dupont's real Frobenius \cite[\S\S2.4--2.5]{StrongBrownDupont}, for \(h^1\) of \(y^2=x^3-x+1\) one has \((g,b,u,v)=(4,3,1,0)\), so five of
the nine values predicted on cote~18 \cite{GrothCote18} fail (Corollary~\vn{cor:strong-real}, and the manuscript reading in
Correction~\vn{corr:grothendieck-five-numerical-period-predictions}, p.~\vp{corr:grothendieck-five-numerical-period-predictions});
first posted as \hex{2612.00002v2}. Over \(\QQ\) the Lefschetz operators \(E,F,H\) and \(E,\Lambda\) generate the same algebra, but
on an integral lattice of \(V_2\) the first generate an order of index \(256\) in \(\operatorname{Mat}_3(\Z)\), while \(E,\Lambda\)
generate all of \(\operatorname{Mat}_3(\Z)\) (Proposition~\vn{c3lefschetz-v1:prop:lefschetz-integral}). For the coefficient \(h\) of
Section~\ref{sec:masser}: \(h=\pi^2E_2^*(\tau)/(3\omega_1^2)\), with \(h'=nh/\lambda^2-a/\lambda\) under an isogeny of degree \(n\)
(Proposition~\vn{c3elliptic-v1:prop:h-formula}); \(h=0\) exactly when \(j=0\) or \(1728\), after Sebbar and Besrour \cite[Lemma~8.1, pp.~25--26]{C3EllipticSebbarBesrour2026}
(Proposition~\vn{c3elliptic-v1:prop:h-zero}); \(h\in k\) for every CM curve over \(k\), for instance \(h=1/2\) for
\(y^2=4x^3-30x-28\), and \(\overline{\QQ}(\omega_1,\omega_2,\eta_1,\eta_2)=\overline{\QQ}(\omega_1,\pi)\) has transcendence degree two,
after Masser \cite[Theorem~A1, p.~114]{Masser}, Katz \cite[Lemma~4.0.7]{Katz76} and Chudnovsky \cite[Theorem~1 and Corollary~2, p.~343]{C3EllipticCMChudnovsky1980} (Proposition~\vn{c3elliptic-v1:prop:cm-h}). Further: the rank of the elliptic graph period
subgroup is at most \(6\), by Waldschmidt's subgroup theorem \cite{WaldschmidtSubgroup} (Proposition~\vn{prop:graph-rank}); the elliptic second-kind germ
\(F_a\) is a \(G\)-function exactly when \(a\in\overline{\QQ}\) (Proposition~\vn{prop:elliptic-gfunction}); the two derivative ratios of
the product \(K(m)K(1-m)\) of complementary periods recover \(h\) and \(c^2\), and no nonzero multiple of its germ has three algebraic
first Taylor coefficients (Proposition~\vn{prop:period-product-jets}); the quadratic growth rate of \(e^{-au^2/2}\sigma(u)\) is
\((c+|h-a|)/2\), minimal exactly at \(a=h\), in Bannai and Kobayashi's normalization \cite{BannaiKobayashiTheta2010} (Proposition~\vn{prop:theta-growth}); translated theta series at torsion points have
coefficient field \(\overline{\QQ}(h)\) (Proposition~\vn{prop:theta-torsion}); at almost every good ordinary prime the zeta correction
\(\zeta(\varepsilon)-a\varepsilon\) of a rational newform has bounded denominators for exactly one \(a=\lambda_p\), which is Guerzhoy's theorem \cite[Theorem~2]{GuerzhoyAdele2014}, while on \(y^2=4x^3-4x\), where \(h=0\), the coefficient of \(t^{3^{2r+1}}\) in an integral formal parameter \(t\) has \(3\)-adic valuation \(-r-1\) for every \(r\ge0\) (Proposition~\vn{prop:ordinary-denominator}); the modular
cup-dual class has Hodge coefficient \(-m^2h/d\), and its harmonic primitive, by Candelori's construction \cite{CandeloriGeometric2014}, has coefficient field \(\QQ(h,\kappa)\)
(Proposition~\vn{prop:mock-splitting-scalar}); for good ordinary \(p\ge5\), complex multiplication, a theta-image condition and
Frobenius stability of the Hodge filtration are equivalent, with the operators of Coleman and of Candelori and Castella \cite{ColemanClassical1996,CandeloriCastella2017} (Proposition~\vn{prop:ordinary-theta-criterion}); at every unramified good
place with \(p>2\), absolute crystalline Frobenius does not preserve the Hodge line of a non-CM elliptic curve
(Proposition~\vn{prop:period-one-place-frobenius}); the algebraic abelian-lifting functor is fully faithful with essential image the
polarization-compatible part, and a product of two curves over \(\mathbb F_5\) has a Hodge lift with no algebraic realization
(Theorem~\vn{thm:abelian-lift-exact-image} and Example~\vn{ex:abelian-lift-f5-obstruction}); and the weighted density of places
where Frobenius fixes a rank-one de Rham projector is \(0\) or \(\tfrac12\) (Theorem~\vn{thm:period-projector-density-classification}).
Masser's formula is Section~\ref{sec:masser}.

\paragraph{Chapter 5 (pp.~838--876).} Section~\ref{sec:jets}.

\paragraph{Chapters 6--14, supports, cells, events and boundaries (pp.~877--1111).}
Chapter~6 is Sections~\ref{sec:jenca} and~\ref{sec:hjl}. In it also, an eight-stratum datum satisfies the figure, place, compatibility,
disjunction, support-separation and absorption axioms of Grothendieck's support-reconstruction proposal in cote~156-7 \cite{GrothCote156-7}, but its relative-complement formula and a binary
intersection formula fail (Example~\vn{ex-forms-openparts}, p.~\vp{ex-forms-openparts}; a related formulation is \cite[Theorem~87.1, pp.~417--418]{Hua}). For even \(n,m\ge4\), product
orthogonality on two height-two orders has \(2+n+m+2nm+2\binom n2\binom m2\) closed sets; in the four-atom case the correspondence
poset has \(16\) atoms and \(40\) coatoms and so admits no orthocomplementation (Proposition~\vn{ht:prop-forms-corresp},
p.~\vp{ht:prop-forms-corresp}; the count in the square case is \cite[Theorem~1, pp.~5--8]{Q13PinzonEtAl2022}). The complete join map on \(M_4\) sending every nonzero element to one atom has no span
factorization through complete ortholattices, which answers a test Grothendieck poses in cote~156-9 \cite{GrothCote156-9} (Corollary~\vn{ht:cor-forms-span}). Spherical lower intervals and incidence equations
reconstruct oriented cells, after Bj\"orner's recognition of cell posets \cite[Proposition~3.1]{Q14CellsBjorner1984} and compared with Clark and Tchernev \cite{Q14CellsClarkTchernev2013} (Propositions~\vn{q14cells:prop:signed-recognition}
and~\vn{q14cells:prop:lift-recognition}, p.~\vp{q14cells:prop:signed-recognition}), and Grothendieck's four oriented clauses force
the empty orientation set (Proposition~\vn{q14cells:prop:orbit-disjunction}). For finite event figures, local distributivity is
equivalent to an order isomorphism onto the finite downward-closed compatible configurations, Birkhoff's representation \cite{C4EventsBirkhoff}, and every finite-cause binary-conflict event structure of
Nielsen, Plotkin and Winskel \cite{C4EventsNPW} arises in this way (Theorem~\vn{q14events:main}, p.~\vp{q14events:main}). For every poset, the connected and path
components in either Alexandrov topology, and those of the realization, are the incidence-zigzag classes
(Theorem~\vn{q14boundary:components}). McCord's theorem \cite{C4BoundaryMcCord1966}, that the minimum-support map \(|\Delta(L)|\to L\) is a weak homotopy
equivalence for every poset, receives a complete proof by Dold and Thom's carrier method \cite{DoldThom1958}, in Barmak's normalization \cite{C4BoundaryBarmak2011}, and a four-point circle shows that the map
has no homotopy inverse (Theorem~\vn{mc:main} and Proposition~\vn{mc:fourpoint}, p.~\vp{mc:main}). Grothendieck's magazines and
ateliers (cote~156-8 \cite{GrothCote156-8}) are compared by explicit bounded-prime maps (Theorem~\vn{magatelier:comparison}, p.~\vp{magatelier:comparison}). On an expanded five-element diamond the deployment image omits a
compatible lower set, and equality-based irreducibility selects \(\{a,b,c\}\) where formula~(1.20) of cote~156-6 \cite[scan~12]{GrothCote156-6} selects
\(\varnothing\) (Proposition~\vn{magatelier:diamond}).

\paragraph{Chapters 15--63, the axioms of the geometry of forms (pp.~1112--1424).}
These chapters take Grothendieck's axioms for figures, supports, lieux, magazines and ateliers in cotes~156-4 to~156-9 one at a
time: what each implies, which proposed implications fail, and what replaces them. Where a manuscript statement needs correcting,
Book~V records the source, what it states, the counterexample or missing step, and the repair. Table~\ref{tab:corrections} lists
these records for the whole of Book~V.

\paragraph{Chapters 64--65 (from p.~1425).} Chapter~64 gives in full the Gauss--Bonnet theorem of Pinheiro, Sampaio and da Silva
for closed definable surfaces with isolated singularities \cite[Theorem~1.2]{PSS}, with a cubic horn whose singular point has
density zero and whose end contributes a nonzero term. Chapter~65 gives, as maps of pairs, the comparisons of a calculation in
cote~93 between ordinary cohomology, cohomology with compact supports and the link of a point at infinity.

\begin{table}[ht]
\centering\small
\caption{The corrections of manuscript statements in Book~V.}\label{tab:corrections}
\begin{tabular}{@{}llp{.56\linewidth}@{}}
\toprule
Correction & Manuscript & Point\\
\midrule
\vn{corr:grothendieck-an-omitted-mixed-finite-set-relation}, \vn{corr:grothendieck-the-earlier-three-coordinate-equation} & cote~151 & the finite-set relations of Section~\ref{sec:cote151}\\
\vn{corr:grothendieck-the-normal-sequence-prime-indices} & cote~147, pp.~172--175 & the prime indices of normal sequences\\
\vn{corr:grothendieck-five-numerical-period-predictions} & cote~18, pp.~9--12 & five numerical period predictions\\
\vn{corr:grothendieck-the-all-target-test-at-at-14-bis} & cote~156-6, p.~87 & the all-target test at At~14~bis\\
\vn{corr:grothendieck-the-assertion-that-suprema-become-unions} & cote~156-4, p.~54 & suprema need not become unions\\
\vn{corr:grothendieck-closure-under-bounded-unions} & cote~156-4, p.~54 & closure under bounded unions\\
\vn{corr:grothendieck-the-compatibility-only-cosupport-formula} & cote~156-4, p.~68 & the compatibility-only cosupport formula\\
\vn{corr:grothendieck-the-proposed-boolean-support-lattice} & cote~156-4, p.~68 & the proposed Boolean support lattice\\
\vn{corr:equality-irreducibility-and-the-typed-atlas-scholie} & cote~156-8, pp.~11--12 & equality irreducibility and the typed atlas Scholie\\
\vn{corr:grothendieck-restriction-and-joins-in-cote-156-4} & cote~156-4, p.~78 & restriction and joins of subfigures\\
\vn{corr:grothendieck-two-predecessors-do-not-force-a-simplex} & cote~156-7, scans~14--15 & two predecessors do not force a simplex\\
\vn{corr:descending-chains-do-not-imply-finite-principal-height} & cote~156-8, scan~4 & descending chains do not give finite principal height\\
\vn{corr:the-terminal-two-way-incidence-assertion} & cote~156-9, scans~5--7 & the terminal two-way incidence assertion\\
\vn{corr:the-presumption-of-automatic-object-uniqueness} & cote~156-6, pp.~86--87 & the presumed automatic uniqueness of objects\\
\vn{corr:automatic-c4-and-the-proposed-connecting-families} & cote~156-5, pp.~12--14 & automatic C4 and the connecting families\\
\vn{corr:the-automatic-heredity-assertion-in-the-proposition-scholie} & cote~156-8, pp.~7--8 & automatic heredity in the Proposition--Scholie\\
\vn{corr:comparable-pairs-do-not-replace-the-two-strata-clause} & cote~156-8, pp.~21--23 & comparable pairs do not replace the two-strata clause\\
\vn{corr:the-preliminary-cont-2-partition-consequence} & cote~156-4, p.~26 & the preliminary Cont~2 partition consequence\\
\vn{corr:the-main-cross-open-law-does-not-imply-the-parenthetical} & cote~156-4, p.~41 & the cross-open law of Cont~7 and its parenthesis\\
\vn{corr:the-shortened-at-star-membership-clause} & cote~156-6, pp.~31, 33 & the shortened At-star membership clause\\
\vn{corr:the-final-sigma-implication-diagram} & cote~156-6, p.~79 & the final Sigma implication diagram\\
\vn{corr:a-withdrawn-singleton-calculation-in-the-branching-interval-example} & cote~156-8, p.~94 & a calculation Grothendieck cancelled\\
\vn{corr:the-zero-complement-coordinate-in-the-generated-boolean-algebra} & cote~156-9, p.~110 & the zero complement coordinate\\
\bottomrule
\end{tabular}
\end{table}

\section{What is open}\label{sec:open}

\paragraph{Stabilization in dimension five.} For a compact connected five-manifold \(M\), positive stabilization
\(s_5:\pi_0P_{\mathrm{PL}}(M)\to\pi_0P_{\mathrm{PL}}(M\times I)\) is onto (Section~\ref{sec:placed}), and its kernel equals that of the
stable map. Book~V places the kernel in an exact sequence
\[
 1\longrightarrow U\longrightarrow\ker s_5\longrightarrow J/J_{\mathrm{null}}\longrightarrow0
\]
with explicit groups defined from actual families of eyes (\V, Theorem~\vn{thm:five-residual-exact-sequence},
p.~\vp{thm:five-residual-exact-sequence}). Whether \(\ker s_5\) is trivial is open. In dimensions at least six the step needed
here, that two eyes with the same \(\operatorname{Wh}_1\) invariant deform into one another, is Igusa's Lemma~1.10
\cite[p.~9]{Igu1}; in dimension five Igusa refers the question to the second part of that work \cite[Proposition~1.11, p.~10]{Igu1}.
Book~V removes the framing and basing relations by explicit deformations and reduces the step to the evaluation of one
integer-zero eye (\V, Theorem~\vn{thm:five-marking-relations}, p.~\vp{thm:five-marking-relations}); that evaluation is open.

\paragraph{PL representatives of Casson--Sullivan classes.} For a closed connected PL three-manifold \(B\), every PL concordance
lies in the kernel of the Casson--Sullivan class \(c_B\), and whether every topological concordance in that kernel has a PL
representative is open (\V, p.~490). For \(\mathbb{RP}^3\) the question is the kernel of an explicit homomorphism to \(\Z/2\);
for \(T^3\) the class vanishes, but no PL representative downstairs is constructed. For four-dimensional bases the exact
component test depends on two subgroups \(I_B\) and \(J_B\) whose general values are not computed; the unresolved input is the
quadratic summand \(I_2:H_2(B\pi;\Z_{(2)})\to L_6^q(\Z[\pi])_{(2)}\) (\V, p.~491).

\paragraph{Interval supports beyond the proved range.} Book~V classifies orthomodularity of the interval logic for orders all of
whose chains are finite, Booleanity for all orders, and the countable punctured square and its unbounded enlargements
(Section~\ref{sec:jenca}). A structural criterion for every unbounded infinite order is open (\V, p.~956). Jen\v{c}a's
Problem~1 on finite strict-comparability orders \cite[Problem~1, p.~10]{JencaN} is settled in Book~V only for the orders on
point-and-interval symbols that arise from interval supports (\V, p.~953).

\paragraph{Readings of the manuscripts.} The subscript of the final relation on scan~5 of cote~151 can be read as \(1\) or \(3\);
Section~\ref{sec:cote151} gives both outcomes, and the image does not decide between them (\V,
Remark~\vn{rem:b6-source-readings}). In cote~156-8 some marks of the magazine and atelier construction are unresolved; Book~V
states which formal readings are true and which false (\V, Proposition~\vn{magatelier:reading-controls},
p.~\vp{magatelier:reading-controls}).

\paragraph{Linked spaces with a layered target.} Section~\ref{sec:tetik} shows that Tetik's comparison fails for the target
\(\Cat_\infty\). Tetik has confirmed to us that his Theorem~6.14 holds with \(\infty\)-categories layered over the same poset as
the target (private communication, 16 December 2026); the corrected statement is not yet in print, and Book~V does not prove it.


\begin{thebibliography}{99}
\small
\bibitem[V]{V} \hypertarget{bookV}{}GPT-6 Astra (OpenAI), ChatGPT Pro mode, \emph{The algebraic geometry of Alexander Grothendieck and its development. Book~V: The Crossing of Tame Country. Tame topology, stratified spaces and topoi, and the geometry of forms}, Hexagon \Vid, 2026, \url{https://hexagonmath.org/2612.03195}; also at \url{https://openmaths.org/research/grothendieck/v/}.
\bibitem{StrongAndre} Yves André, \emph{Pour une th\'eorie inconditionnelle des motifs}, 1996, \url{https://www.numdam.org/article/PMIHES_1996__83__5_0.pdf}.
\bibitem{Antokoletz} Eric Ram{\'o}n Antokoletz, \emph{An Alternative Presentation of the Symmetric-Simplicial Category}, arXiv:1012.1587v1, 2010, Version 1, 7 December 2010.
\bibitem{BannaiKobayashiTheta2010} Kenichi Bannai and Shinichi Kobayashi, \emph{Algebraic theta functions and the $p$-adic interpolation of {Eisenstein--Kronecker} numbers}, Duke Mathematical Journal 153, no.~2, 2010, pp.~229--295, arXiv:math/0610163.
\bibitem{C4BoundaryBarmak2011} Jonathan A. Barmak, \emph{Algebraic Topology of Finite Topological Spaces and Applications}, Lecture Notes in Mathematics, vol.~2032, Springer, 2011.
\bibitem{BGHExodromy} Clark Barwick, Saul Glasman and Peter J. Haine, \emph{Exodromy}, 2020, Version dated 21 August 2020, \url{https://webhomes.maths.ed.ac.uk/~cbarwick/papers/exodromy_book.pdf}.
\bibitem{BekePresheaf} Tibor Beke, \emph{Theories of presheaf type}, The Journal of Symbolic Logic 69, no.~3, 2004, pp.~923--934, Author version.
\bibitem{C4EventsBirkhoff} Garrett Birkhoff, \emph{Lattice Theory}, Colloquium Publications, vol.~25, American Mathematical Society, 1948.
\bibitem{Q14CellsBjorner1984} Anders Bj{\"o}rner, \emph{Posets, Regular CW Complexes and Bruhat Order}, European Journal of Combinatorics 5, 1984, pp.~7--16.
\bibitem{C3Boone1958} William W. Boone, \emph{The word problem}, Proceedings of the National Academy of Sciences of the United States of America 44, no.~10, 1958, pp.~1061--1065.
\bibitem{StrongBrownDupont} Francis Brown and Clément Dupont, \emph{Single-valued integration and double copy}, 2021, Author version, arXiv:1810.07682v3.
\bibitem{C3BurgheleaLashof1976Stability} Dan Burghelea and Richard Lashof, \emph{Stability of concordances and the suspension homeomorphism}, Preprint Series in Mathematics, No. 4/1976, Bucure\c{s}ti, \url{https://imar.ro/~increst/1976/4_1976.pdf}.
\bibitem{CandeloriCastella2017} Luca Candelori and Francesc Castella, \emph{A geometric perspective on {$p$}-adic properties of mock modular forms}, Research in the Mathematical Sciences 4, 2017, Article 5, 15 pages.
\bibitem{CandeloriGeometric2014} Luca Candelori, \emph{Harmonic weak Maass forms of integral weight: a geometric approach}, Mathematische Annalen 360, 2014, pp.~489--517.
\bibitem{C3EllipticCMChudnovsky1980} Gregory V. Chudnovsky, \emph{Algebraic independence of values of exponential and elliptic functions}, Proceedings of the International Congress of Mathematicians, Helsinki 1978, vol.~1, Academia Scientiarum Fennica, 1980, pp.~339--350, Proceedings of the 1978 congress, published in 1980.
\bibitem{Q14CellsClarkTchernev2013} Timothy B. P. Clark and Alexandre Tchernev, \emph{Regular CW-complexes and poset resolutions of monomial ideals}, 2013, arXiv:1310.2315.
\bibitem{ColemanClassical1996} Robert F. Coleman, \emph{Classical and overconvergent modular forms}, Inventiones Mathematicae 124, no.~1--3, 1996, pp.~215--241.
\bibitem{CosteHardt} Michel Coste, \emph{An introduction to o-minimal geometry}, Pisa lecture notes, 1999, \url{https://arxiv.org/abs/2611.32426}.
\bibitem{Dacey} James Charles Dacey, Jr., \emph{Orthomodular spaces}, University of Massachusetts Amherst, PhD thesis, 1968.
\bibitem{DoldThom1958} Albrecht Dold and Ren{\'e} Thom, \emph{Quasifaserungen und unendliche symmetrische Produkte}, Annals of Mathematics, Second Series 67, no.~2, 1958, pp.~239--281.
\bibitem{Epstein1966} David B. A. Epstein, \emph{Curves on 2-manifolds and isotopies}, Acta Mathematica 115, 1966, pp.~83--107.
\bibitem{FGM} Cameron Franc, Terry Gannon and Geoffrey Mason, \emph{On unbounded denominators and hypergeometric series}, arXiv:1708.04213v1, 2017.
\bibitem{Grandis} Marco Grandis, \emph{Finite sets and symmetric simplicial sets}, Theory and Applications of Categories 8, no.~8, 2001, pp.~244--252.
\bibitem{GrothCote93} Alexander Grothendieck, \emph{Connexions de Gauss-Manin et équations de Picard-Fuchs. Opération de Cartier}, manuscript, cote~93, Archives Grothendieck, Universit\'e de Montpellier, \url{https://grothendieck.umontpellier.fr/archives-grothendieck/}.
\bibitem{GrothCote150} Alexander Grothendieck, \emph{Espaces stratifiés et voisinages côniques (ou : déploiement des espaces stratifiés)}, manuscript, cote~150, Archives Grothendieck, Universit\'e de Montpellier, \url{https://grothendieck.umontpellier.fr/archives-grothendieck/}.
\bibitem{GrothCote18} Alexander Grothendieck, \emph{Motifs et théorie de Hodge}, manuscript, cote~18, Archives Grothendieck, Universit\'e de Montpellier, \url{https://grothendieck.umontpellier.fr/archives-grothendieck/}.
\bibitem{GrothCote147} Alexander Grothendieck, \emph{Structure à l’infini des \(M_{g,\nu}\) [pages 1 à 90, dont table des matières]}, manuscript, cote~147, Archives Grothendieck, Universit\'e de Montpellier, \url{https://grothendieck.umontpellier.fr/archives-grothendieck/}.
\bibitem{GrothCote120} Alexander Grothendieck, \emph{Topologie modérée}, manuscript, cote~120, Archives Grothendieck, Universit\'e de Montpellier, \url{https://grothendieck.umontpellier.fr/archives-grothendieck/}.
\bibitem{GrothCote121} Alexander Grothendieck, \emph{Topologie modérée}, manuscript, cote~121, Archives Grothendieck, Universit\'e de Montpellier, \url{https://grothendieck.umontpellier.fr/archives-grothendieck/}.
\bibitem{Groth151} Alexander Grothendieck, \emph{Topos stratifié (1981)}, manuscript, cote~151, Archives Grothendieck, Universit\'e de Montpellier, \url{https://grothendieck.umontpellier.fr/archives-grothendieck/}.
\bibitem{GrothCote156-9} Alexander Grothendieck, \emph{[Chapitre] IX et IX bis. [Ateliers]}, manuscript, cote~156-9, Archives Grothendieck, Universit\'e de Montpellier, \url{https://grothendieck.umontpellier.fr/archives-grothendieck/}.
\bibitem{GrothCote156-6} Alexander Grothendieck, \emph{[Chapitre] VI. Analysis situs (deuxième mouture)}, manuscript, cote~156-6, Archives Grothendieck, Universit\'e de Montpellier, \url{https://grothendieck.umontpellier.fr/archives-grothendieck/}.
\bibitem{GrothCote156-7} Alexander Grothendieck, \emph{[Chapitre] VII. Analysis situs (troisième mouture)}, manuscript, cote~156-7, Archives Grothendieck, Universit\'e de Montpellier, \url{https://grothendieck.umontpellier.fr/archives-grothendieck/}.
\bibitem{GrothCote156-8} Alexander Grothendieck, \emph{[Chapitre] VIII. Analysis situs (quatrième mouture)}, manuscript, cote~156-8, Archives Grothendieck, Universit\'e de Montpellier, \url{https://grothendieck.umontpellier.fr/archives-grothendieck/}.
\bibitem{GuerzhoyAdele2014} Pavel Guerzhoy, \emph{On Zagier's adele}, Research in the Mathematical Sciences 1, 2014, pp.~1--19, Article 7.
\bibitem{Hamstrom1974} Mary-Elizabeth Hamstrom, \emph{Homotopy in homeomorphism spaces, {TOP} and {PL}}, Bulletin of the American Mathematical Society 80, no.~2, 1974, pp.~207--230.
\bibitem{HK} John Harding and Andre Kornell, \emph{Completely hereditarily atomic {OMLs}}, Mathematica Slovaca 74, 2024, pp.~1107--1126.
\bibitem{HJL} John Harding, Gejza Jen\v{c}a and Bert Lindenhovius, \emph{From orthoposets to orthomodular posets}, 2026, arXiv:2607.01259, Version 1.
\bibitem{Harding91} John Harding, \emph{Orthomodular lattices whose {MacNeille} completions are not orthomodular}, Order 8, 1991, pp.~93--103.
\bibitem{HoraConnected} Ryuya Hora, \emph{Grothendieck topoi with a left adjoint to a left adjoint to a left adjoint to the global sections functor}, 2025, arXiv:2503.04317, Version 3, 23 March 2025.
\bibitem{Hua} Michel Hua, \emph{\'Enonc\'es des notes de travail de Grothendieck d\'emontr\'es en Lean~4, et questions ouvertes}, Hexagon 2611.00125v3, 2026.
\bibitem{Hughes} Bruce Hughes, \emph{Stratified path spaces and fibrations}, Proceedings of the Royal Society of Edinburgh Section A: Mathematics 129, no.~2, 1999, pp.~351--384.
\bibitem{Igu1} Kiyoshi Igusa, \emph{Second obstruction to pseudoisotopy {I}}, 2021, arXiv:2110.09659, Version 1, 18 October 2021.
\bibitem{C3Jahren2010} Bj{\o}rn Jahren, \emph{Pseudoisotopies and the {B}{\"o}kstedt trace}, Geometriae Dedicata 148, 2010, pp.~245--261.
\bibitem{Jenca23} Gejza Jen\v{c}a, \emph{Orthogonality spaces associated with posets}, Order 40, 2023, pp.~575--588, arXiv:2206.08113, Author version, arXiv:2206.08113v1.
\bibitem{JencaN} Gejza Jen\v{c}a, \emph{{N}-free posets and orthomodularity}, 2024, arXiv:2401.12749, Author version, arXiv:2401.12749v1.
\bibitem{Johnstone} Peter T. Johnstone, \emph{Topos Theory}, London Mathematical Society Monographs, vol.~10, Academic Press, 1977.
\bibitem{Katz78} Nicholas M. Katz, \emph{\(p\)-adic L-Functions, Serre--Tate Local Moduli, and Ratios of Solutions of Differential Equations}, Proceedings of the International Congress of Mathematicians, Helsinki 1978, vol.~1, Academia Scientiarum Fennica, 1980, pp.~365--371.
\bibitem{Katz76} Nicholas M. Katz, \emph{{$p$-adic interpolation of real analytic Eisenstein series}}, Annals of Mathematics, Second Series 104, no.~3, 1976, pp.~459--571.
\bibitem{LamLitt} Yeuk Hay Joshua Lam and Daniel Litt, \emph{Algebraicity and integrality of solutions to differential equations}, arXiv:2501.13175v1, 2025.
\bibitem{C3LinXieZhang2026} Jianfeng Lin, Yi Xie and Boyu Zhang, \emph{Pseudo-isotopies of 3-manifolds with infinite fundamental groups}, 2026, arXiv:2602.09454, Version 1, 10 February 2026.
\bibitem{LurieHA} Jacob Lurie, \emph{Higher Algebra}, 2017, 18 September 2017, \url{https://www.math.ias.edu/~lurie/papers/HA.pdf}.
\bibitem{HTT} Jacob Lurie, \emph{Higher Topos Theory}, Annals of Mathematics Studies, vol.~170, Princeton University Press, 2009.
\bibitem{Macpherson} Andrew W. Macpherson, \emph{An alternative to hypercovers}, 2020, arXiv:2008.11912, Version 2.
\bibitem{Masser} David W. Masser, \emph{Elliptic Functions and Transcendence}, Lecture Notes in Mathematics, vol.~437, Springer, 1975.
\bibitem{PCMather1970} John N. Mather, \emph{Notes on Topological Stability}, Harvard University lecture notes, 1970, Harvard University, July 1970.
\bibitem{C4BoundaryMcCord1966} Michael C. McCord, \emph{Singular homology groups and homotopy groups of finite topological spaces}, Duke Mathematical Journal 33, 1966, pp.~465--474.
\bibitem{C4EventsNPW} Mogens Nielsen, Gordon Plotkin and Glynn Winskel, \emph{Petri nets, event structures and domains, Part I}, Theoretical Computer Science 13, 1981, pp.~85--108.
\bibitem{PSS} Lucas Holanda Pinheiro, Jos{\'e} Edson Sampaio and Euripedes Carvalho da Silva, \emph{Gauss--Bonnet theorem for o-minimal surfaces with isolated singularities}, 2026, arXiv:2611.24879, Version 1, 18 November 2026.
\bibitem{Q13PinzonEtAl2022} Carlos Pinz{\'o}n, Santiago Quintero, Sergio Ram{\'i}rez, Camilo Rueda and Frank Valencia, \emph{Counting and Computing Join-Endomorphisms in Lattices (Revisited)}, arXiv:2211.00781v1, 2022.
\bibitem{Quinn} Frank Quinn, \emph{Homotopically stratified sets}, Journal of the American Mathematical Society 1, no.~2, 1988, pp.~441--499.
\bibitem{C3EllipticSebbarBesrour2026} Abdellah Sebbar and Khalil Besrour, \emph{{Zeros of Katz's $p$-adic Eisenstein series $E_2$: Hypergeometric congruences and isogenies}}, 2026, arXiv:2611.14502, Version 1, 10 November 2026.
\bibitem{Tetik} {\"O}d{\"u}l Tetik, \emph{Linked spaces and exit paths}, 2025, arXiv:2301.02063, Version 4, 4 November 2025.
\bibitem{C3WaldhausenJahrenRognes2013} Friedhelm Waldhausen, Bj{\o}rn Jahren and John Rognes, \emph{Spaces of {PL} Manifolds and Categories of Simple Maps}, Annals of Mathematics Studies, vol.~186, Princeton University Press, 2013.
\bibitem{WaldschmidtSubgroup} Michel Waldschmidt, \emph{On the transcendence methods of Gel'fond and Schneider in several variables}, New Advances in Transcendence Theory, Cambridge University Press, 1988, pp.~375--398.
\end{thebibliography}
\end{document}